\documentclass[12pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{needspace}
\usepackage{float}
\usepackage{longtable}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,calc}
\usepackage[margin=1.15in]{geometry}
\usepackage{xurl}
\usepackage{listings}
\usepackage{xcolor}
\lstdefinestyle{leanstyle}{
  basicstyle=\ttfamily\footnotesize,
  columns=fullflexible,keepspaces=true,
  breaklines=true,breakindent=2em,
  frame=lines,framesep=6pt,xleftmargin=0pt,
  aboveskip=10pt,belowskip=10pt,
  commentstyle=\color{black!60}\itshape,
  morecomment=[l]{--},morecomment=[s]{/-}{-/},
  keywordstyle=\bfseries,
  morekeywords={import,namespace,end,section,noncomputable,structure,def,theorem,abbrev,variable,where,by,fun,Type,Prop,Set},
  extendedchars=true,inputencoding=utf8,
  literate={×}{{$\times$}}1 {Λ}{{$\Lambda$}}1 {φ}{{$\varphi$}}1 {…}{{\ldots}}1
           {₁}{{$_1$}}1 {₂}{{$_2$}}1 {ℝ}{{$\mathbb{R}$}}1 {→}{{$\to$}}1
           {↔}{{$\leftrightarrow$}}1 {∀}{{$\forall$}}1 {∃}{{$\exists$}}1 {∈}{{$\in$}}1
           {∧}{{$\wedge$}}1 {≤}{{$\le$}}1 {⟨}{{$\langle$}}1 {⟩}{{$\rangle$}}1
}
\lstdefinestyle{leancell}{style=leanstyle,frame=none,aboveskip=-0.9\baselineskip,belowskip=-0.3\baselineskip,basicstyle=\ttfamily\scriptsize,xleftmargin=0pt,breakindent=1.5em}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\usepackage{etoolbox}
\newcommand{\aerer}{%
  \setlength{\abovedisplayskip}{14pt plus 4pt minus 2pt}%
  \setlength{\belowdisplayskip}{14pt plus 4pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{12pt plus 3pt minus 2pt}%
  \setlength{\belowdisplayshortskip}{12pt plus 3pt minus 2pt}%
  \setlength{\jot}{8pt}}
\appto\normalsize{\aerer}
\appto\small{\aerer}
\setlist{itemsep=5pt,topsep=8pt}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{application}[theorem]{Numerical application}

\newtheorem{convention}[theorem]{Convention}
\newtheorem{procedure}[theorem]{Procedure}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\crefname{introthm}{Theorem}{Theorems}
\crefname{procedure}{Procedure}{Procedures}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Fr}{\mathcal{F}}
\DeclareMathOperator{\Pos}{Pos}
\DeclareMathOperator{\orig}{orig}
\DeclareMathOperator{\crd}{coord}
\DeclareMathOperator{\dec}{dec}
\DeclareMathOperator{\can}{can}
\DeclareMathOperator{\Region}{reg}
\newcommand{\fsub}{\boxminus}
\newcommand{\fadd}{\boxplus}
\newcommand{\gadd}{\oplus}
\newcommand{\emb}{\iota}
\newcommand{\rb}{\rho}
\newcommand{\fp}[2]{[#1]_{#2}}
\newcommand{\Rect}{\mathcal{R}}
\newcommand{\lean}[1]{\nolinkurl{#1}}

\newcommand{\FigFramedPosition}{%
\begin{tikzpicture}[x=1.05cm,y=1cm,>=Stealth]
  \draw[->] (-0.8,0) -- (9.2,0) node[right] {$G$};
  \draw (0,0.08) -- (0,-0.08); \draw (3,0.08) -- (3,-0.08); \draw (7,0.08) -- (7,-0.08);
  \node[below] at (0,-0.1) {$0$};
  \node[below] at (3,-0.1) {$o$};
  \node[below] at (7,-0.1) {$o+x$};
  \node[below=14pt] at (0,0) {\small $O$};
  \fill (0,0) circle (2.2pt);
  \fill[blue] (3,0) circle (2.2pt);
  \fill[red] (7,0) circle (2.2pt);
  \draw[->,thick,blue] (0,0.55) -- node[above] {$o$} (3,0.55);
  \draw[->,thick,red] (3,0.55) -- node[above] {$x$} (7,0.55);
  \draw[->,thick] (0,1.45) -- node[above] {$\Pos(\fp{x}{o})=o+x$} (7,1.45);
  \draw[densely dotted] (0,0) -- (0,1.45);
  \draw[densely dotted] (3,0) -- (3,0.55);
  \draw[densely dotted] (7,0) -- (7,1.45);
\end{tikzpicture}}

\newcommand{\FigFibre}{%
\begin{tikzpicture}[x=1.05cm,y=1cm,>=Stealth]
  \draw[->] (-1.9,0) -- (9.6,0) node[right] {$G$};
  \foreach \t/\l in {0/0,3/r,5/s,7/g,8.4/t} {\draw (\t,0.08) -- (\t,-0.08) node[below] {$\l$};}
  \draw[densely dashed,red] (7,0) -- (7,3.0);
  \fill[red] (7,0) circle (2.2pt);
  \fill (0,0.6) circle (1.8pt);
  \draw[->,thick] (0,0.6) -- (7,0.6);
  \node[left] at (-0.1,0.6) {$\fp{g}{0}$};
  \fill[blue] (3,1.2) circle (1.8pt);
  \draw[->,thick,blue] (3,1.2) -- (7,1.2);
  \node[left,blue] at (2.9,1.2) {$\fp{g-r}{r}$};
  \fill[teal] (5,1.8) circle (1.8pt);
  \draw[->,thick,teal] (5,1.8) -- (7,1.8);
  \node[left,teal] at (4.9,1.8) {$\fp{g-s}{s}$};
  \fill[violet] (8.4,2.4) circle (1.8pt);
  \draw[->,thick,violet] (8.4,2.4) -- (7,2.4);
  \node[right,violet] at (8.5,2.4) {$\fp{g-t}{t}$};
  \node[above,red] at (7,3.0) {$\Pos=g$};
\end{tikzpicture}}

\newcommand{\FigCoherent}{%
\begin{tikzpicture}[x=1.0cm,y=1cm,>=Stealth]
  \draw[->] (-0.6,0) -- (11.2,0) node[right] {$G$};
  \foreach \t/\l in {0/0,3/o_1,7/o_2,10/o_1+o_2} {\draw (\t,0.08) -- (\t,-0.08) node[below] {$\l$};}
  \fill (3,0) circle (2pt); \fill (7,0) circle (2pt);
  \draw[->,thick,blue] (3,0.6) -- node[above] {$D_1=\fp{x_1}{o_1}$} (7,0.6);
  \draw[densely dotted] (3,0) -- (3,0.6); \draw[densely dotted] (7,0) -- (7,0.6);
  \draw[->,thick,red] (7,-1.0) -- node[below] {$D_2=\fp{x_2}{o_2}$} (3,-1.0);
  \draw[densely dotted] (7,-0.5) -- (7,-1.0); \draw[densely dotted] (3,-0.5) -- (3,-1.0);
  \draw[->,thick] (0,1.6) -- node[above] {$D_1\fadd D_2=\fp{o_1+o_2}{0}$} (10,1.6);
  \draw[densely dotted] (0,0) -- (0,1.6); \draw[densely dotted] (10,0) -- (10,1.6);
\end{tikzpicture}}

\newcommand{\FigFunction}{%
\begin{tikzpicture}[>=Stealth,
    box/.style={draw,thick,rounded corners=2pt,minimum width=1.0cm,minimum height=0.75cm},
    outn/.style={minimum height=0.75cm}]
  \node[outn,gray] (in1) at (0,1.6) {$(a,b)$};
  \node[box] (f1) at (2.2,1.6) {$\delta$};
  \node[outn] (o1) at (5.2,1.6) {$a-b,\ \ b-a$};
  \node[box] (p1) at (8.2,1.6) {$+$};
  \node[outn] (r1) at (10.4,1.6) {$0$};
  \draw[->,gray] (in1) -- (f1); \draw[->] (f1) -- (o1); \draw[->] (o1) -- (p1); \draw[->] (p1) -- (r1);
  \node[left] at (-0.7,1.6) {(a)};
  \node[outn,gray] (in2) at (0,0) {$(a,b)$};
  \node[box] (f2) at (2.2,0) {$\Delta$};
  \node[outn] (o2) at (5.2,0) {$\fp{a-b}{b},\ \ \fp{b-a}{a}$};
  \node[box] (p2) at (8.2,0) {$\fadd$};
  \node[outn] (r2) at (10.4,0) {$\fp{a+b}{0}$};
  \draw[->,gray] (in2) -- (f2); \draw[->] (f2) -- (o2); \draw[->] (o2) -- (p2); \draw[->] (p2) -- (r2);
  \node[left] at (-0.7,0) {(b)};
\end{tikzpicture}}

\newcommand{\FigForget}{%
\begin{tikzpicture}[x=0.62cm,y=1cm,>=Stealth]
  \begin{scope}
    \draw[->] (-4.8,0) -- (4.8,0);
    \foreach \t/\l in {-4/b-a,0/0,4/a-b} {\draw (\t,0.08) -- (\t,-0.08) node[below] {$\l$};}
    \draw[->,thick,blue] (0,0.55) -- node[above] {$a-b$} (4,0.55);
    \draw[->,thick,red] (0,1.3) -- node[above] {$b-a$} (-4,1.3);
    \fill (0,0) circle (2.2pt);
    \node at (0,2.3) {$(a-b)+(b-a)=0$};
    \node at (0,-1.1) {(a)};
  \end{scope}
  \begin{scope}[xshift=6.4cm]
    \draw[->] (-0.6,0) -- (8.8,0);
    \foreach \t/\l in {0/0,2.5/b,6.5/a} {\draw (\t,0.08) -- (\t,-0.08) node[below] {$\l$};}
    \draw[->,thick,blue] (2.5,0.55) -- node[above] {$\fp{a-b}{b}$} (6.5,0.55);
    \draw[->,thick,red] (6.5,1.3) -- node[above] {$\fp{b-a}{a}$} (2.5,1.3);
    \fill[blue] (6.5,0) circle (2.2pt);
    \fill[red] (2.5,0) circle (2.2pt);
    \node at (4.5,2.3) {$\Pos=a$,\ \ $\Pos=b$};
    \node at (4.5,-1.1) {(b)};
  \end{scope}
\end{tikzpicture}}

\newcommand{\FigDiagrams}{%
\begin{tikzcd}[ampersand replacement=\&,column sep=normal,row sep=large]
\Fr(G)^2 \arrow[r,"\Pos\times\Pos"] \arrow[rrr,bend left=28,"\fadd"] \&
G^2 \arrow[r,"+"] \& G \arrow[r,"\emb"] \& \Fr(G)
\end{tikzcd}
\qquad
\begin{tikzcd}[ampersand replacement=\&,column sep=large,row sep=large]
\Fr(G)^2 \arrow[r,"\fsub"] \arrow[d,"\mathrm{pr}_1"'] \& \Fr(G) \arrow[d,"\Pos"] \\
\Fr(G) \arrow[r,"\Pos"'] \& G
\end{tikzcd}}

\newcommand{\FigSpecial}{%
\begin{tikzpicture}[x=0.52cm,y=1cm,>=Stealth]
  \begin{scope}
    \draw[->] (-5.6,0) -- (5.6,0);
    \foreach \t/\l in {-4.5/-a,0/0,4.5/a} {\draw (\t,0.08) -- (\t,-0.08) node[below] {$\l$};}
    \draw[->,thick,blue] (-4.5,0.55) -- node[above] {$\fp{2a}{-a}$} (4.5,0.55);
    \draw[->,thick,red] (4.5,1.35) -- node[above] {$\fp{-2a}{a}$} (-4.5,1.35);
    \fill (0,0) circle (2.4pt);
    \node at (0,-1.1) {(a)\ \ $b=-a$};
  \end{scope}
  \begin{scope}[xshift=6.6cm]
    \draw[->] (-0.6,0) -- (10.6,0);
    \foreach \t/\l in {0/0,4.5/a,9/2a} {\draw (\t,0.08) -- (\t,-0.08) node[below] {$\l$};}
    \fill[blue] (4.5,0.55) circle (2.4pt);
    \node[above,blue] at (4.5,0.6) {$\fp{0}{a}$};
    \draw[densely dotted] (4.5,0) -- (4.5,0.55);
    \draw[->,thick] (0,1.6) -- node[above] {$\fp{2a}{0}$} (9,1.6);
    \node at (4.5,-1.1) {(b)\ \ $b=a$};
  \end{scope}
\end{tikzpicture}}

\newcommand{\FigGeneralUV}{%
\begin{tikzpicture}[x=0.95cm,y=1cm,>=Stealth]
  \draw[->] (-0.6,0) -- (14.6,0) node[right] {$G$};
  \foreach \t/\l in {0/0,2/o,5/u,7.5/v,10/p,12.5/u+v} {\draw (\t,0.08) -- (\t,-0.08) node[below] {$\l$};}
  \draw[->,thick,blue] (2,0.55) -- node[above] {$U=\fp{x}{o}$} (5,0.55);
  \draw[->,thick,red] (10,0.55) -- node[above] {$V=\fp{y}{p}$} (7.5,0.55);
  \draw[->,thick,teal] (7.5,-0.95) -- (5,-0.95);
  \node[left,teal] at (4.9,-0.95) {$U\fsub V=\fp{u-v}{v}$};
  \draw[->,thick,violet] (5,-1.65) -- (7.5,-1.65);
  \node[right,violet] at (7.6,-1.65) {$V\fsub U=\fp{v-u}{u}$};
  \draw[densely dotted] (5,-0.5) -- (5,-1.65);
  \draw[densely dotted] (7.5,-0.5) -- (7.5,-1.65);
  \draw[->,thick] (0,1.6) -- node[above] {$U\fadd V=(U\fsub V)\fadd(V\fsub U)=\fp{u+v}{0}$} (12.5,1.6);
\end{tikzpicture}}

\newcommand{\FigPlane}{%
\begin{tikzpicture}[scale=1.0,>=Stealth]
  \draw[->] (-0.4,0) -- (6.6,0);
  \draw[->] (0,-0.4) -- (0,5.0);
  \node[below left] at (0,0) {$O$};
  \coordinate (A) at (1,3); \coordinate (B) at (4,1); \coordinate (S) at (5,4);
  \draw[->,gray,shorten >=5pt] (0,0) -- (A);
  \draw[->,gray,shorten >=6pt] (0,0) -- (B);
  \draw[densely dashed,gray] (A) -- (S) -- (B);
  \draw[->,thick,blue,shorten <=7pt,shorten >=7pt] ($(B)+(0.12,0.18)$) -- ($(A)+(0.12,0.18)$);
  \node[blue,anchor=south west] at (3.0,2.45) {$\fp{a-b}{b}$};
  \draw[->,thick,red,shorten <=7pt,shorten >=7pt] ($(A)+(-0.12,-0.18)$) -- ($(B)+(-0.12,-0.18)$);
  \node[red,anchor=north east] at (2.0,1.75) {$\fp{b-a}{a}$};
  \fill (A) circle (2.2pt) node[left=3pt] {$a$};
  \fill (B) circle (2.2pt) node[below right] {$b$};
  \fill (S) circle (2.2pt) node[right=3pt] {$\fp{a+b}{0}$};
  \fill (0,0) circle (1.6pt);
\end{tikzpicture}}

\newcommand{\FigRectFrame}{%
\begin{tikzpicture}[>=Stealth]
  \begin{scope}[scale=1.5]
    \draw[->] (-0.25,0) -- (1.6,0) node[right] {$\xi$};
    \draw[->] (0,-0.25) -- (0,1.6) node[above] {$\eta$};
    \draw[thick,fill=gray!12] (0,0) rectangle (1,1);
    \node at (0.5,0.5) {$\square$};
    \node[below] at (1,0) {\small$1$};
    \node[left] at (0,1) {\small$1$};
    \node[below left] at (0,0) {\small$0$};
  \end{scope}
  \draw[->,thick] (3.1,1.2) to[bend left=18] node[above] {$\varphi_B$} (5.2,1.2);
  \draw[->,thick] (5.2,0.5) to[bend left=18] node[below] {$\varphi_B^{-1}$} (3.1,0.5);
  \begin{scope}[xshift=6.0cm,scale=0.7]
    \draw[->] (-0.3,0) -- (6.4,0) node[right] {$x$};
    \draw[->] (0,-0.3) -- (0,5.6) node[above] {$y$};
    \draw[thick,red,fill=red!8] (2,1) rectangle (5,4.5);
    \fill[red] (2,1) circle (2.6pt);
    \node[below left,red] at (2,1) {$c$};
    \draw[->,thick,red] (2,1) -- (5,1);
    \node[below,red] at (3.5,1) {$w$};
    \draw[->,thick,red] (2,1) -- (2,4.5);
    \node[left,red] at (2,2.75) {$h$};
    \node[red] at (3.5,2.9) {$B$};
  \end{scope}
\end{tikzpicture}}

\newcommand{\FigAinB}{%
\begin{tikzpicture}[scale=0.72,>=Stealth]
  \draw[->] (-0.4,0) -- (9.2,0) node[right] {$x$};
  \draw[->] (0,-0.4) -- (0,9.4) node[above] {$y$};
  \foreach \u/\x in {0/3,1/5,2/7} {\draw[gray!60,densely dotted] (\x,0.4) -- (\x,8.8);
     \node[gray,above] at (\x,8.8) {\scriptsize $\xi=\u$};}
  \foreach \v/\y in {0/1,1/4,2/7} {\draw[gray!60,densely dotted] (0.4,\y) -- (8.4,\y);
     \node[gray,right] at (8.4,\y) {\scriptsize $\eta=\v$};}
  \draw[thick,blue,fill=blue!7] (1,2) rectangle (5,8);
  \node[blue] at (2.1,6.9) {$A$};
  \draw[thick,red,fill=red!12] (3,1) rectangle (5,4);
  \node[red] at (4.1,2.5) {$B$};
  \fill[red] (3,1) circle (2.6pt); \node[red,anchor=east,fill=white,inner sep=1pt] at (2.8,1.0) {$b$};
  \fill[blue] (1,2) circle (2.6pt); \node[blue,below] at (1,1.9) {$a$};
  \draw[<->,red] (3,0.5) -- node[fill=white,inner sep=1pt] {\scriptsize $w_B$} (5,0.5);
  \draw[<->,red] (5.45,1) -- node[right] {\scriptsize $h_B$} (5.45,4);
\end{tikzpicture}}

\newcommand{\FigMinkowski}{%
\begin{tikzpicture}[scale=0.95,>=Stealth]
  \draw[->] (-0.4,0) -- (7.8,0) node[right] {$x$};
  \draw[->] (0,-0.4) -- (0,7.2) node[above] {$y$};
  \fill (0,0) circle (1.8pt); \node[below left] at (0,0) {$O$};
  \draw[thick,blue,fill=blue!8] (0.4,2.5) rectangle (1.9,4);
  \node[blue] at (0.72,3.72) {$A$};
  \fill[blue] (0.4,2.5) circle (2.2pt); \node[blue,left] at (0.35,2.5) {$a$};
  \draw[thick,red,fill=red!8] (3,0.5) rectangle (4.5,2.5);
  \node[red] at (3.35,2.15) {$B$};
  \fill[red] (3,0.5) circle (2.2pt); \node[red,below] at (3,0.45) {$b$};
  \draw[thick,black!65,densely dashed] (3.4,3) rectangle (6.4,6.5);
  \node[black!75,anchor=north east] at (6.35,6.45) {$A\oplus B$};
  \fill[black!75] (3.4,3) circle (2.2pt); \node[black!75,left] at (3.35,3.0) {$a+b$};
  \coordinate (p) at (1.2,3.2); \coordinate (q) at (3.8,1.4); \coordinate (r) at (5.0,4.6);
  \draw[->,thick,blue!75!black] (0,0) -- (p);
  \draw[->,thick,red!75!black] (0,0) -- (q);
  \draw[->,densely dotted,thick,red!75!black] (p) -- (r);
  \draw[->,densely dotted,thick,blue!75!black] (q) -- (r);
  \fill (p) circle (2.2pt); \node[above] at (1.25,3.25) {$p$};
  \fill (q) circle (2.2pt); \node[right] at (3.85,1.35) {$q$};
  \fill (r) circle (2.4pt); \node[above=2pt] at (r) {$r=p+q$};
\end{tikzpicture}}

\crefname{application}{numerical application}{numerical applications}
\Crefname{application}{Numerical application}{Numerical applications}
\crefname{conjecture}{conjecture}{conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\newcommand{\PaperRef}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\PaperNumber}[1]{\hyperref[#1]{\ref*{#1}}}
\begin{document}

\title[Affine Calculus of Framed Positions]{Affine Calculus of Framed Positions}

\author{Comlan Alain Tsigbe}

\date{12 November 2026}

\begin{abstract}
Suppose that a function returns the two differences $a-b$ and $b-a$, while the numbers $a$ and $b$ themselves are not available. With ordinary numbers the two outputs always add up to $0$, and we prove that no function of these two outputs can return $a+b$ in groups such as $\Z$, $\R$ or $\R^n$. The \emph{Affine Calculus of Framed Positions} removes this obstruction by changing what the difference function returns: its output is a framed object, a pair (origin, coordinate), which keeps the origin from which the difference is measured. From the two outputs alone, the framed sum returns $a+b$; more precisely, the framed sum of any coherent pair of outputs is the sum of the two origins they carry. We characterise the outputs of the difference function as the coherent pairs, prove that the framed difference is the unique difference that moves the origin while preserving position, and describe how a computation is carried out inside a frame. The construction is then lifted to an abstract setting in which objects serve as their own frames; axis-parallel rectangles, which act on the plane as diagonal affine maps and add by Minkowski sum, provide a complete non-commutative example. The main results have been formally verified in the Lean~4 proof assistant with the Mathlib library, and all numerical examples have been recomputed in exact rational arithmetic.
\end{abstract}

\maketitle
\pagestyle{plain}

\section{Introduction}\label{sec-intro}

\subsection{The problem}
Consider a function that, from two elements $a$ and $b$ of an additive group, returns the two differences
\[
a-b\qquad\text{and}\qquad b-a .
\]
We only see the outputs: the numbers $a$ and $b$ themselves are not available. Can the sum $a+b$ be computed from the two outputs?

With ordinary numbers the answer is negative. The two outputs always add up to $0$,
\[
(a-b)+(b-a)=0,
\]
and the same two outputs can come from different pairs: $(7,3)$ and $(9,5)$ both produce $4$ and $-4$, while $a+b$ equals $10$ in the first case and $14$ in the second. \Cref{thmA} below turns this observation into a theorem: in $\Z$, $\R$ or $\R^n$, no function of the two ordinary differences returns $a+b$.

\subsection{The idea}
The information lost by the ordinary difference is the \emph{origin} from which it is measured. In an affine space the difference of two points $A$ and $B$ is the vector $\overrightarrow{BA}$, the position of $A$ seen from $B$ \cite{Weyl1918}, \cite[Chapter~2]{Berger1987}, \cite[Chapter~II, \S 9]{Bourbaki1989}, \cite[Chapter~2]{Gallier2011}; the vector alone does not determine $A$, the pair $(B,\overrightarrow{BA})$ does.

The \emph{Affine Calculus of Framed Positions} changes what the difference function returns. Its output is a \emph{framed object}
\[
\Delta(a,b)=\fp{a-b}{b},
\]
a pair made of an origin $b$ and a local coordinate $a-b$, read as ``the coordinate $a-b$, measured from the origin $b$''. The guiding rule of the calculus is
\begin{center}
\emph{position} $=$ \emph{origin} $+$ \emph{local coordinate},
\end{center}
and the framed sum $\fadd$ combines two framed objects through their positions. With these outputs the identity
\begin{equation}\label{eq-signature}
(a-b)+(b-a)=a+b
\end{equation}
holds for all $a$ and $b$, provided ``$-$'' is read as the framed difference function and ``$+$'' as the framed sum (\PaperRef{conv-signs}{Convention}). The result is computed from the two outputs alone: it is the sum of the two origins they carry. This is \emph{not} a statement about ordinary subtraction, which \cref{thmA} rules out.

\subsection{Main results}
Let $G$ be an additive commutative group. A framed object is a pair $\fp{x}{o}=(o,x)\in G\times G$ with origin $o$ and coordinate $x$; its position is $o+x$. The framed difference function and the framed sum are
\[
\Delta(a,b):=\fp{a-b}{b},\qquad \fp{x}{o}\fadd\fp{y}{p}:=\fp{(o+x)+(p+y)}{0}.
\]
Two framed objects $D_1=\fp{x_1}{o_1}$ and $D_2=\fp{x_2}{o_2}$ form a \emph{coherent pair} if each one arrives at the origin of the other: $o_1+x_1=o_2$ and $o_2+x_2=o_1$.

\begin{introthm}[Impossibility for ordinary differences; \lean{no_function_of_differences}]\label{thmA}
There exists a function $\varphi\colon G\times G\to G$ with $\varphi(a-b,\ b-a)=a+b$ for all $a,b\in G$ if and only if $g+g=0$ for every $g\in G$. In particular no such function exists for $G=\Z$, $\R$ or $\R^n$.
\end{introthm}

\begin{introthm}[The sum of two outputs; \lean{coherent_sum}, \lean{delta_sum}]\label{thmB}
For every coherent pair $(D_1,D_2)$,
\[
D_1\fadd D_2=\fp{o_1+o_2}{0}.
\]
In particular, for all $a,b\in G$, the two outputs of the framed difference function satisfy
\[
\Delta(a,b)\fadd\Delta(b,a)=\fp{a+b}{0},
\]
and this value is computed from the two outputs alone.
\end{introthm}

\begin{introthm}[The outputs are the coherent pairs; \lean{coherent_iff}, \lean{delta_injective}]\label{thmC}
A pair $(D_1,D_2)$ of framed objects is coherent if and only if there exist $a,b\in G$ with $D_1=\Delta(a,b)$ and $D_2=\Delta(b,a)$; the pair $(a,b)$ is then unique, namely $a=o_2$ and $b=o_1$.
\end{introthm}

\begin{introthm}[Uniqueness of the framed difference; \lean{fsub_unique}]\label{thmD}
Let $S$ be a binary operation on framed objects. Then $S$ is the framed difference $\fsub$ if and only if, for all $U,V$, the origin of $S(U,V)$ is the position of $V$ and the position of $S(U,V)$ is the position of $U$.
\end{introthm}

\begin{introthm}[Objects as frames; \lean{FrameData.delta_sum}]\label{thmE}
Let $X$ be a set of objects with a binary operation $\gadd$, in which every object $B$ defines a frame through a localisation map $A\mapsto L_B(A)$ and a decoding map $\ell\mapsto D_B(\ell)$ satisfying the reconstruction law $D_B(L_B(A))=A$. Then the abstract difference function $\Delta_{\mathbf F}(A,B):=(B,L_B(A))$ satisfies $\Delta_{\mathbf F}(A,B)\fadd\Delta_{\mathbf F}(B,A)=\can(A\gadd B)$, computed from the two outputs alone.
\end{introthm}

\begin{introthm}[Rectangles as frames; \lean{rect_delta_sum}]\label{thmF}
For axis-parallel rectangles $A$ and $B$ of the plane, the output $\Delta(A,B)$ is the rectangle $A$ expressed in the frame of $B$; decoding it returns $A$ exactly (corner, width and height), and the framed sum of the two outputs $\Delta(A,B)$ and $\Delta(B,A)$ is the Minkowski sum of $A$ and $B$.
\end{introthm}

\Cref{thmA} is proved in \cref{sec-problem}, \cref{thmB,thmC,thmD} in \cref{sec-main}, \cref{thmE} in \cref{sec-abstract} and \cref{thmF} in \cref{sec-rectangles}. The full proofs are in the Lean development described in \cref{sec-lean} and \PaperRef{app-lean}{Appendix}; a name in typewriter type, such as \lean{delta_sum}, refers to the relevant statement in Lean.

\subsection{Nature of the results}
The proofs are short, and we wish to be precise about where their content lies. \Cref{thmA} shows that the ordinary difference destroys information. \Cref{thmB} shows that the framed output keeps it: an output $\Delta(a,b)$ stores its origin $b$, and its position $b+(a-b)=a$; the framed sum reads these data and adds them. \Cref{thmC} states that the outputs of the function are recognisable from their internal structure alone. In each concrete instance the substantive ingredient is the \emph{reconstruction law} $D_B(L_B(A))=A$; for rectangles it encodes the fact that a rectangle with positive sides is an invertible diagonal affine map. The calculus therefore does not alter arithmetic: it designs the output of the difference function so that the information needed for $a+b$ is not lost.

\subsection{Related work}
The point/vector distinction goes back to Grassmann's calculus of points \cite{Grassmann1844} and was axiomatised by Weyl \cite{Weyl1918}; see \cite{Berger1987,Bourbaki1989,Gallier2011}. The set of representations of a fixed position is a torsor under change of origin (\PaperRef{prop-torsor}{Proposition}); for torsors see \cite{Baez2009}, and for the groupoid point of view on changes of description see \cite{Brown2006}. In robotics, compound coordinate transformations obey the rule ${}^{A}_{C}T={}^{A}_{B}T\,{}^{B}_{C}T$ \cite[Chapter~2]{Craig2005}; this is the reconstruction law of the group-frame instance of \cref{sec-group-frames}. The object addition used for rectangles is the Minkowski sum \cite{Minkowski1903,Schneider2014}. Formal verification uses Lean~4 \cite{deMouraUllrich2021} and Mathlib \cite{mathlib2020}.

\subsection{Organisation}
The notation is summarised in the table that follows this introduction. \Cref{sec-problem} studies the ordinary difference function and proves \cref{thmA}. \Cref{sec-framed} introduces framed positions and the framed operations, and \cref{sec-function} the framed difference function and its outputs. \Cref{sec-compute} explains how a computation is carried out inside a frame, and \cref{sec-algebra} develops the elementary algebra. \Cref{sec-main} proves \cref{thmB,thmC,thmD} with every intermediate step. \Cref{sec-abstract} gives the abstract calculus and \cref{sec-rectangles} the rectangles. Each property is followed by a numerical application, with the same data throughout; \cref{sec-special} then treats a few special numerical cases. \Cref{sec-lean} presents the Lean formalisation, and \cref{sec-final} discusses scope and states a conjecture on shapes that are their own frames.

\section*{Notation}\label{sec-notation}

The following table lists every symbol used in the article, with the place where it is introduced.

\begingroup
\small
\setlength{\LTpre}{6pt}\setlength{\LTpost}{6pt}
\begin{longtable}{@{}p{0.21\textwidth}p{0.53\textwidth}p{0.2\textwidth}@{}}
\toprule
Symbol & Meaning & Introduced in \\
\midrule
\endfirsthead
\toprule
Symbol & Meaning & Introduced in \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Difference functions}}\\[2pt]
$G$ & additive commutative group ($\R$, $\Z$, $\R^n$, \dots) & \cref{sec-problem} \\
$a$, $b$ & the two (unknown) elements of $G$ whose differences are returned & \cref{sec-problem} \\
$\delta(a,b)=a-b$ & ordinary difference function & \PaperRef{def-delta-ordinary}{Definition} \\
$\varphi$ & a function of the two ordinary differences & \cref{thm-impossible} \\
$\Delta(a,b)$ & framed difference function: $\Delta(a,b)=\fp{a-b}{b}$ & \PaperRef{def-Delta}{Definition} \\
$D_1$, $D_2$ & two framed outputs; $D_i=\fp{x_i}{o_i}$ & \PaperRef{def-coherent}{Definition} \\
$o_i$, $x_i$ & origin and coordinate stored in the output $D_i$ & \PaperRef{def-coherent}{Definition} \\
$\overline{D}$ & reverse of a framed output (the trip back) & \PaperRef{def-reverse}{Definition} \\[4pt]
\multicolumn{3}{@{}l}{\emph{Framed positions}}\\[2pt]
$0$, $O$ & neutral element of $G$; global origin & \cref{sec-framed} \\
$\Fr(G)=G\times G$ & set of framed positions & \PaperRef{def-framed}{Definition} \\
$U=(o,x)=\fp{x}{o}$ & framed position with origin $o$ and local coordinate $x$ & \PaperRef{def-framed}{Definition} \\
$V=(p,y)=\fp{y}{p}$ & second framed position, with origin $p$ and coordinate $y$ & \PaperRef{def-ops}{Definition} \\
$\orig(U)$, $\crd(U)$ & origin and local coordinate of $U$ & \PaperRef{def-framed}{Definition} \\
$\Pos(U)=o+x$ & position of $U$ in the global frame & \PaperRef{def-pos}{Definition} \\
$\emb(a)=\fp{a}{0}$ & canonical embedding of $a\in G$ & \PaperRef{def-pos}{Definition} \\
$\rb(U,r)$ & change of origin of $U$ to $r$ & \PaperRef{def-pos}{Definition} \\
$g$; $r,s,t$ & a position; origins used to represent it & \cref{fig-fibre} \\
$U\fsub V$ & framed difference: $U$ expressed from the position of $V$ & \PaperRef{def-ops}{Definition} \\
$U\fadd V$ & framed sum: sum of positions, in the global frame & \PaperRef{def-ops}{Definition} \\
$u$, $v$ & positions $\Pos U$, $\Pos V$ in proofs and figures & \cref{thm-general} \\
$\Fr_g$ & fibre of $\Pos$ over $g\in G$ (all representations of $g$) & \PaperRef{prop-torsor}{Proposition} \\
$S$ & an arbitrary binary operation on $\Fr(G)$ & \cref{thm-unique} \\
$p=2n$, $i=2m+1$ & in \PaperRef{prop-parity}{Proposition}: an even and an odd integer & \PaperRef{prop-parity}{Proposition} \\
$\mathrm{pr}_1$ & first projection $(U,V)\mapsto U$ & \cref{fig-diagrams} \\
$\Fr(G)^2$, $G^2$ & $\Fr(G)\times\Fr(G)$ and $G\times G$ & \cref{fig-diagrams} \\[4pt]
\multicolumn{3}{@{}l}{\emph{Abstract frame calculus}}\\[2pt]
$X$, $\Lambda$ & sets of objects and of local data & \PaperRef{def-framedata}{Definition} \\
$\gadd$ & addition of objects & \PaperRef{def-framedata}{Definition} \\
$L_B(A)$ & local data of the object $A$ in the frame of $B$ & \PaperRef{def-framedata}{Definition} \\
$D_B(\ell)$ & object decoded from the local data $\ell$ in the frame $B$ & \PaperRef{def-framedata}{Definition} \\
$e$ & global frame & \PaperRef{def-framedata}{Definition} \\
$P=(B,\ell)$ & representation: local data $\ell$ in the frame $B$ & \cref{sec-abstract} \\
$\dec(P)$, $\can(A)$ & decoded object; canonical (global) representation & \cref{sec-abstract} \\
$\Delta_{\mathbf F}(A,B)$ & abstract difference function: $A$ expressed in the frame of $B$ & \cref{sec-abstract} \\
$H$ & group used as a set of frames & \cref{sec-group-frames} \\[4pt]
\multicolumn{3}{@{}l}{\emph{Rectangles}}\\[2pt]
$R=(c,w,h)$ & rectangle with corner $c$, width $w>0$, height $h>0$ & \PaperRef{def-rect}{Definition} \\
$\Rect$ & set of rectangles & \PaperRef{def-rect}{Definition} \\
$\square$ & unit square $((0,0),1,1)$ & \PaperRef{def-rect}{Definition} \\
$\Region(R)$ & region $[c_1,c_1+w]\times[c_2,c_2+h]$ occupied by $R$ & \PaperRef{def-rect}{Definition} \\
$\varphi_R$, $\varphi_R^{-1}$ & affine map from the frame of $R$ to the global frame, and its inverse & \cref{sec-rect-maps} \\
$(\xi,\eta)$ & local coordinates in the frame of a rectangle & \cref{sec-rect-maps} \\
$a$, $b$ & in \cref{sec-rectangles}: corners of the rectangles $A$, $B$ & \PaperRef{def-LD}{Definition} \\
$w_A,h_A$; $w_B,h_B$ & width and height of $A$; of $B$ & \PaperRef{def-LD}{Definition} \\
$\ell=(k,\lambda,\mu)$ & local data of a rectangle: corner $k$, width $\lambda$, height $\mu$ & \PaperRef{def-LD}{Definition} \\
$A\gadd B$ & sum of rectangles (corners and sides added) & \cref{sec-minkowski} \\
$K+M$ & Minkowski sum $\{p+q: p\in K,\ q\in M\}$ of two sets & \cref{sec-minkowski} \\
$p$, $q$, $r$ & in \cref{sec-minkowski}: points of the plane, $r=p+q$ & \PaperRef{prop-minkowski}{Proposition} \\
$\sigma$, $m$ & auxiliary quantities in the proof of \PaperRef{prop-minkowski}{Proposition} & \PaperRef{prop-minkowski}{Proposition} \\
\end{longtable}
\endgroup

\section{Ordinary differences lose the origin}\label{sec-problem}

Throughout, $G$ denotes an additive commutative group with neutral element $0$.

\begin{definition}[Ordinary difference function]\label{def-delta-ordinary}
The \emph{ordinary difference function} is $\delta\colon G\times G\to G$, $\delta(a,b):=a-b$.
\end{definition}

\begin{proposition}[Two ordinary outputs always cancel; \lean{coordinates_cancel}, \lean{ordinary_iff}]\label{prop-cancel}
For all $a,b\in G$, $\delta(a,b)+\delta(b,a)=0$. Consequently $\delta(a,b)+\delta(b,a)=a+b$ holds if and only if $a+b=0$.
\end{proposition}

\begin{proof}
$\delta(a,b)+\delta(b,a)=(a-b)+(b-a)=a-b+b-a=0$. The equation $0=a+b$ is then the stated condition.
\end{proof}

\begin{theorem}[\cref{thmA}; \lean{no_function_of_differences}]\label{thm-impossible}
There exists $\varphi\colon G\times G\to G$ with $\varphi\bigl(\delta(a,b),\delta(b,a)\bigr)=a+b$ for all $a,b\in G$ if and only if $g+g=0$ for every $g\in G$.
\end{theorem}

\begin{proof}
\par\smallskip\emph{Necessity.} Let $\varphi$ be such a function and let $g\in G$.
\par\smallskip\emph{Step 1 (first pair).} For $(a,b)=(g,0)$ the outputs are $g-0=g$ and $0-g=-g$, hence $\varphi(g,-g)=g+0=g$.
\par\smallskip\emph{Step 2 (second pair).} For $(a,b)=(g+g,g)$ the outputs are $(g+g)-g=g$ and $g-(g+g)=-g$, the same as in Step~1; hence $\varphi(g,-g)=(g+g)+g$.
\par\smallskip\emph{Step 3 (comparison).} Steps~1 and~2 give $g=(g+g)+g$, hence $g+g=0$.
\par\smallskip\emph{Sufficiency.} If $g+g=0$ for every $g$, then $b=-b$ for every $b$, so $a+b=a-b$. The function $\varphi(x,y):=x$ satisfies $\varphi(a-b,b-a)=a-b=a+b$.
\end{proof}

In $\Z$, $\R$ or $\R^n$ the element $g=1$ (or a nonzero vector) satisfies $g+g\neq0$, so no such function exists. The proof makes the loss of information explicit: the pairs $(g,0)$ and $(g+g,g)$ have the same differences but different sums.

\begin{application}[\PaperRef{prop-cancel}{Proposition} and \PaperRef{thm-impossible}{Theorem}]\label{an-impossible}
For $(a,b)=(7,3)$ the ordinary outputs are $\delta(7,3)=4$ and $\delta(3,7)=-4$, with sum $0\neq10=a+b$. The pair $(9,5)$ gives the same outputs $4$ and $-4$, while $a+b=14$: no function $\varphi$ can return both $10$ and $14$ from $(4,-4)$.
\end{application}

\Cref{fig-forget}(a) shows why: the two ordinary outputs are drawn from a single origin and cancel. \Cref{fig-forget}(b) shows the remedy developed in the next sections: each output keeps its own origin.

\begin{figure}[ht]
\centering
\FigForget
\caption{(a) Ordinary differences: the outputs $a-b$ and $b-a$ are drawn from a common origin and cancel. (b) Framed differences: the outputs $\fp{a-b}{b}$ and $\fp{b-a}{a}$ keep their origins; they arrive at the positions $a$ and $b$.}
\label{fig-forget}
\end{figure}

\section{Framed positions}\label{sec-framed}

A global origin $O$, with coordinate $0$, is fixed once and for all.

\subsection{Frames and positions}

\begin{definition}[Framed position]\label{def-framed}
A \emph{framed position} over $G$ is a pair $U=(o,x)\in G\times G$. We call $o=\orig(U)$ its \emph{origin} and $x=\crd(U)$ its \emph{local coordinate}, and we use the bracket notation $\fp{x}{o}:=(o,x)$. The set of framed positions is $\Fr(G):=G\times G$.
\end{definition}

The origin $o$ defines a \emph{local frame}: the same line, with the same unit, but with $o$ as zero. The coordinate $x$ is measured in this local frame.

\begin{definition}[Position, embedding, change of origin]\label{def-pos}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The \emph{position} of $U=(o,x)$ is $\Pos(U):=o+x\in G$: the coordinate of the same point in the global frame.
\item The \emph{canonical embedding} is $\emb\colon G\to\Fr(G)$, $\emb(a):=\fp{a}{0}=(0,a)$: an ordinary element is a framed position whose frame is the global one.
\item For $r\in G$, the \emph{change of origin} of $U$ to $r$ is $\rb(U,r):=\bigl(r,\ \Pos(U)-r\bigr)$: the same point, read in the frame whose origin is $r$.
\end{enumerate}
\end{definition}

\begin{figure}[ht]
\centering
\FigFramedPosition
\caption{A framed position $\fp{x}{o}$. The local frame has its origin at $o$; the local coordinate $x$ is measured from $o$. The position in the global frame (origin $O$) is $o+x$.}
\label{fig-framed}
\end{figure}

\begin{application}[\PaperRef{def-pos}{Definition}]\label{an-pos}
In $G=\R$, the framed position $U=\fp{4}{3}$ has position $\Pos U=3+4=7$. Its change of origin to $5$ is $\rb(U,5)=(5,\,7-5)=\fp{2}{5}$, with position $5+2=7$: the point has not moved. All the framed positions $\fp{7-r}{r}$, $r\in\R$, represent the same point $7$ (\cref{fig-fibre}).
\end{application}

\begin{figure}[ht]
\centering
\FigFibre
\caption{One position, several frames. The framed positions $\fp{g}{0}$, $\fp{g-r}{r}$, $\fp{g-s}{s}$ and $\fp{g-t}{t}$ have different origins and different local coordinates, but the same position $g$. Passing from one to another is a change of origin (\PaperRef{prop-torsor}{Proposition}).}
\label{fig-fibre}
\end{figure}

\subsection{The two framed operations}

\begin{definition}[Framed difference and framed sum]\label{def-ops}
For $U=(o,x)$ and $V=(p,y)$ in $\Fr(G)$ we define
\begin{align}
U\fsub V &:= \bigl(\Pos(V),\ \Pos(U)-\Pos(V)\bigr)=\bigl(p+y,\ (o+x)-(p+y)\bigr), \label{eq-def-fsub}\\
U\fadd V &:= \bigl(0,\ \Pos(U)+\Pos(V)\bigr)=\bigl(0,\ (o+x)+(p+y)\bigr). \label{eq-def-fadd}
\end{align}
\end{definition}

The framed difference $U\fsub V$ expresses $U$ in the frame whose origin is the position of $V$; the framed sum combines the two positions and writes the result in the global frame. Both are computed with the ordinary operations of $G$ on the components; only their meaning on pairs is new. In bracket notation the framed sum reads
\[
\fp{x}{o}\fadd\fp{y}{p}=\fp{(o+x)+(p+y)}{0}.
\]

\begin{application}[\PaperRef{def-ops}{Definition}]\label{an-ops}
For $U=\fp{4}{3}$ and $V=\fp{-2}{10}$, with positions $7$ and $8$, we have $U\fsub V=(8,\ 7-8)=\fp{-1}{8}$, which starts at $8$ and arrives at $7$, and $U\fadd V=\fp{7+8}{0}=\fp{15}{0}$.
\end{application}

\section{The framed difference function}\label{sec-function}

\subsection{Definition and outputs}

\begin{definition}[Framed difference function]\label{def-Delta}
The \emph{framed difference function} is $\Delta\colon G\times G\to\Fr(G)$,
\[
\Delta(a,b):=\emb(a)\fsub\emb(b)=\fp{a-b}{b}.
\]
\end{definition}

The output $\Delta(a,b)$ contains two pieces of information: its origin $b$ and its coordinate $a-b$. Its coordinate is the ordinary difference $\delta(a,b)$; its origin is what $\delta$ forgets. \Cref{fig-function} compares the two functions.

\begin{figure}[ht]
\centering
\FigFunction
\caption{(a) The ordinary difference function $\delta$ returns $a-b$ and $b-a$; their sum is $0$. (b) The framed difference function $\Delta$ returns $\fp{a-b}{b}$ and $\fp{b-a}{a}$; their framed sum is $\fp{a+b}{0}$. In both cases the pair $(a,b)$ (in grey) is not available to the person who only sees the outputs.}
\label{fig-function}
\end{figure}

\begin{convention}\label{conv-signs}
Inside the Affine Calculus of Framed Positions, and only there, ``$a-b$'' denotes the output $\Delta(a,b)$ and ``$+$'' between framed objects denotes $\fadd$. With this convention the identity~\eqref{eq-signature} is the second statement of \cref{thmB}. Whenever ambiguity is possible we keep the symbols $\Delta$ and $\fadd$.
\end{convention}

\subsection{Coherent pairs}

\begin{definition}[Coherent pair]\label{def-coherent}
Two framed objects $D_1=\fp{x_1}{o_1}$ and $D_2=\fp{x_2}{o_2}$ form a \emph{coherent pair} if each one arrives at the origin of the other:
\[
o_1+x_1=o_2\qquad\text{and}\qquad o_2+x_2=o_1 .
\]
\end{definition}

Coherence is a property of the two objects alone; it can be checked without knowing where they come from (\cref{fig-coherent}). Adding the two equations gives $x_1+x_2=0$: the coordinates of a coherent pair are opposite.

\begin{figure}[ht]
\centering
\FigCoherent
\caption{A coherent pair: $D_1$ starts at $o_1$ and arrives at $o_2$; $D_2$ starts at $o_2$ and arrives at $o_1$. Their framed sum is $\fp{o_1+o_2}{0}$. For the outputs of the framed difference function, $D_1=\Delta(a,b)$ and $D_2=\Delta(b,a)$, one has $o_1=b$ and $o_2=a$.}
\label{fig-coherent}
\end{figure}

\begin{lemma}[\lean{delta_coherent}]\label{lem-Delta-coherent}
For all $a,b\in G$, $\bigl(\Delta(a,b),\Delta(b,a)\bigr)$ is a coherent pair.
\end{lemma}

\begin{proof}
Here $o_1=b$, $x_1=a-b$, $o_2=a$ and $x_2=b-a$. Then $o_1+x_1=b+(a-b)=a=o_2$ and $o_2+x_2=a+(b-a)=b=o_1$.
\end{proof}

\begin{definition}[Reverse]\label{def-reverse}
The \emph{reverse} of a framed object $D=\fp{x}{o}$ is the trip back to its origin, $\overline{D}:=\fp{-x}{o+x}$.
\end{definition}

For every $D$, the pair $(D,\overline D)$ is coherent, and $\overline{\Delta(a,b)}=\Delta(b,a)$ (\lean{reverse_coherent}, \lean{reverse_delta}). A single output therefore determines the other one.

\begin{application}[\PaperRef{def-Delta}{Definitions}, \PaperNumber{def-coherent} and \PaperNumber{def-reverse}]\label{an-outputs}
For $(a,b)=(7,3)$ the outputs are $\Delta(7,3)=\fp{4}{3}$ and $\Delta(3,7)=\fp{-4}{7}$. They form a coherent pair: the first arrives at $3+4=7$, the origin of the second, and the second arrives at $7-4=3$, the origin of the first. The reverse of the first is $\overline{\fp{4}{3}}=\fp{-4}{3+4}=\fp{-4}{7}$, that is, the second output.
\end{application}

\section{How a computation is carried out in a frame}\label{sec-compute}

This section explains how any expression of the calculus is evaluated, using only what is stored inside the framed objects.

\subsection{The three moves}
Every computation uses three moves.
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item \emph{Read.} In a framed object $\fp{x}{o}$, read its origin $o$ and its coordinate $x$; the point it reaches is $o+x$.
\item \emph{Operate.} Add or subtract the points reached, with the ordinary operations of $G$.
\item \emph{Write.} Write the result in a frame: either the global frame (origin $0$) or the frame whose origin is a prescribed point.
\end{enumerate}
The framed sum is (M1)--(M2)--(M3) with the global frame; the framed difference is (M1)--(M2)--(M3) with the frame of the second argument. \Cref{fig-diagrams} expresses this by two commutative diagrams.

\begin{figure}[ht]
\centering
\FigDiagrams
\caption{Left: the framed sum factors through positions, $U\fadd V=\emb(\Pos U+\Pos V)$. Right: the framed difference preserves the position of its first argument, $\Pos(U\fsub V)=\Pos(U)$.}
\label{fig-diagrams}
\end{figure}

\begin{procedure}[Evaluating an expression]\label{proc-evaluate}
Let $E$ be an expression built from framed objects with $\fsub$ and $\fadd$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Evaluate the innermost operations first.
\item For $U\fsub V$: read $u=\Pos U$ and $v=\Pos V$; the result is $\fp{u-v}{v}$.
\item For $U\fadd V$: read $u=\Pos U$ and $v=\Pos V$; the result is $\fp{u+v}{0}$.
\item At the end, read the position of the result; it is the answer in the global frame.
\end{enumerate}
\end{procedure}

\subsection{A complete computation from the outputs alone}
Suppose that a framed difference function has returned two outputs $D_1=\fp{x_1}{o_1}$ and $D_2=\fp{x_2}{o_2}$, and nothing else.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Read the first output: origin $o_1$, coordinate $x_1$, point reached $o_1+x_1$.
\item Read the second output: origin $o_2$, coordinate $x_2$, point reached $o_2+x_2$.
\item Check coherence: $o_1+x_1=o_2$ and $o_2+x_2=o_1$.
\item Operate and write: $D_1\fadd D_2=\fp{(o_1+x_1)+(o_2+x_2)}{0}=\fp{o_2+o_1}{0}$, the sum of the two origins.
\end{enumerate}
If the outputs come from a pair $(a,b)$, then $o_1=b$ and $o_2=a$, and the result is $a+b$; it is obtained without $a$ or $b$ being communicated.

\begin{application}[\PaperRef{proc-evaluate}{Procedure}]\label{an-compute}
With the outputs $\fp{4}{3}$ and $\fp{-4}{7}$ alone, the points reached are $3+4=7$ and $7-4=3$; these are the origins of the other output, so the pair is coherent; the framed sum is $\fp{7+3}{0}=\fp{10}{0}$. The hidden pair was $(a,b)=(7,3)$, and we recover $a+b=10$.
\end{application}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Operation & Frame of the result & Position of the result \\
\midrule
$\Pos(U)$ & global frame & $\orig U+\crd U$ \\
$\rb(U,r)$ & origin $r$ & $\Pos U$ \\
$U\fsub V$ & origin $\Pos V$ & $\Pos U$ \\
$U\fadd V$ & global frame (origin $0$) & $\Pos U+\Pos V$ \\
$\Delta(a,b)$ & origin $b$ & $a$ \\
$\emb(a)$ & global frame (origin $0$) & $a$ \\
\bottomrule
\end{tabular}
\caption{How each operation acts on frames and on positions.}
\label{tab-frames}
\end{table}

\section{Elementary algebra}\label{sec-algebra}

\begin{lemma}[Positions of the basic constructions; \lean{pos_emb}, \lean{emb_injective}, \lean{pos_fsub}, \lean{origin_fsub}, \lean{pos_fadd}, \lean{pos_rebase}]\label{lem-basic}
For all $U,V\in\Fr(G)$ and $a,r\in G$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\Pos(\emb(a))=a$; in particular $\emb$ is injective;
\item $\Pos(U\fsub V)=\Pos(U)$ and $\orig(U\fsub V)=\Pos(V)$;
\item $\Pos(U\fadd V)=\Pos(U)+\Pos(V)$;
\item $\Pos(\rb(U,r))=\Pos(U)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\par\smallskip (1) $\Pos(\emb(a))=0+a=a$. If $\emb(a)=\emb(b)$, then $a=\Pos(\emb(a))=\Pos(\emb(b))=b$.
\par\smallskip (2) By definition $\orig(U\fsub V)=\Pos(V)$, and, using associativity and commutativity in $G$,
\begin{align*}
\Pos(U\fsub V)&=\Pos(V)+\bigl(\Pos(U)-\Pos(V)\bigr)\\
&=\bigl(\Pos(V)-\Pos(V)\bigr)+\Pos(U)=0+\Pos(U)=\Pos(U).
\end{align*}
\par\smallskip (3) $\Pos(U\fadd V)=\Pos\bigl(\emb(\Pos(U)+\Pos(V))\bigr)=\Pos(U)+\Pos(V)$ by (1).
\par\smallskip (4) $\Pos(\rb(U,r))=r+(\Pos(U)-r)=\Pos(U)$, as in (2).
\end{proof}

\begin{proposition}[Structure of the framed sum; \lean{fadd_comm}, \lean{fadd_assoc}, \lean{fadd_emb}, \lean{fadd_rebase}]\label{prop-sum}
For all $U,V,W\in\Fr(G)$ and $a,b,r,s\in G$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $U\fadd V=V\fadd U$;
\item $(U\fadd V)\fadd W=U\fadd(V\fadd W)$;
\item $\emb(a)\fadd\emb(b)=\emb(a+b)$, so that $\emb$ is an isomorphism of $(G,+)$ onto the set $\emb(G)$ of framed positions with origin $0$, equipped with $\fadd$;
\item $\rb(U,r)\fadd\rb(V,s)=U\fadd V$.
\end{enumerate}
\end{proposition}

\begin{proof}
\par\smallskip (1) $U\fadd V=\emb(\Pos U+\Pos V)=\emb(\Pos V+\Pos U)=V\fadd U$.
\par\smallskip (2) By \PaperRef{lem-basic}{Lemma}(3), $\Pos(U\fadd V)=\Pos U+\Pos V$, hence
\[
(U\fadd V)\fadd W=\emb\bigl((\Pos U+\Pos V)+\Pos W\bigr)=\emb\bigl(\Pos U+(\Pos V+\Pos W)\bigr)=U\fadd(V\fadd W).
\]
\par\smallskip (3) $\emb(a)\fadd\emb(b)=\emb\bigl(\Pos\emb(a)+\Pos\emb(b)\bigr)=\emb(a+b)$. With injectivity of $\emb$ (\PaperRef{lem-basic}{Lemma}(1)) this gives the isomorphism.
\par\smallskip (4) $\fadd$ depends only on positions, and a change of origin preserves positions (\PaperRef{lem-basic}{Lemma}(4)).
\end{proof}

\begin{remark}\label{rem-not-monoid}
The pair $(\Fr(G),\fadd)$ is a commutative semigroup but not a monoid when $G\neq 0$: since $U\fadd V$ always has origin $0$, no element $E$ satisfies $E\fadd U=U$ for a $U$ with nonzero origin. The framed sum is designed to output global representations.
\end{remark}

\begin{proposition}[Absorption; \lean{absorption}]\label{prop-absorption}
For all $U,V,W\in\Fr(G)$, $(U\fsub V)\fadd W=U\fadd W$.
\end{proposition}

\begin{proof}
$(U\fsub V)\fadd W=\emb\bigl(\Pos(U\fsub V)+\Pos W\bigr)=\emb(\Pos U+\Pos W)=U\fadd W$ by \PaperRef{lem-basic}{Lemma}(2).
\end{proof}

Changing frame does not move the point. Note also that $\Pos(U\fsub U)=\Pos(U)$, which is not $0$ in general: $\fsub$ does not have the algebraic properties of a subtraction (\lean{pos_fsub_self}).

\begin{proposition}[Fibres are torsors; \lean{rebase_transitive}, \lean{rebase_free}]\label{prop-torsor}
For $g\in G$, let $\Fr_g:=\{U\in\Fr(G) : \Pos(U)=g\}$. The map $(r,U)\mapsto\rb(U,r)$ sends $G\times\Fr_g$ to $\Fr_g$, and:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(transitivity)} if $U,V\in\Fr_g$, then $\rb(U,\orig V)=V$;
\item \textup{(freeness)} if $\rb(U,r)=\rb(U,s)$, then $r=s$.
\end{enumerate}
Consequently, $r\mapsto \rb(U,r)$ is a bijection $G\to\Fr_g$ for every $U\in\Fr_g$: the set of representations of a given position is a principal homogeneous space under change of origin (\cref{fig-fibre}).
\end{proposition}

\begin{proof}
The map is well defined by \PaperRef{lem-basic}{Lemma}(4).
\par\smallskip (1) Write $V=(p,y)$ with $p+y=g=\Pos U$. Then $\rb(U,p)=(p,\Pos U-p)=(p,(p+y)-p)=(p,y)=V$.
\par\smallskip (2) Compare the first components: $r=\orig\rb(U,r)=\orig\rb(U,s)=s$.
\par\smallskip Surjectivity follows from (1), injectivity from (2).
\end{proof}

\begin{application}[\PaperRef{prop-sum}{Propositions}, \PaperNumber{prop-absorption} and \PaperNumber{prop-torsor}]\label{an-algebra}
Let $U=\fp{4}{3}$ and $V=\fp{-2}{10}$, with positions $7$ and $8$. The changes of origin $\rb(U,100)=\fp{-93}{100}$ and $\rb(V,-5)=\fp{13}{-5}$ keep these positions, so $\rb(U,100)\fadd\rb(V,-5)=\fp{15}{0}=U\fadd V$. By absorption, $(U\fsub V)\fadd V=\fp{-1}{8}\fadd\fp{-2}{10}=\fp{7+8}{0}=U\fadd V$. Finally, $\rb(U,10)=\fp{-3}{10}$ is the unique representation of the point $7$ with origin $10$.
\end{application}

\section{The main theorems}\label{sec-main}

\subsection{Proof of \texorpdfstring{\cref{thmB}}{Theorem B}}

\begin{theorem}[Sum of a coherent pair; \lean{coherent_sum}]\label{thm-coherent-sum}
For every coherent pair $D_1=\fp{x_1}{o_1}$, $D_2=\fp{x_2}{o_2}$,
\[
D_1\fadd D_2=\fp{o_1+o_2}{0}.
\]
\end{theorem}

\begin{proof}
The proof uses only the data stored in $D_1$ and $D_2$.
\par\smallskip\emph{Step 1 (rule of the framed sum).} By \PaperRef{def-ops}{Definition},
\[
D_1\fadd D_2=\fp{(o_1+x_1)+(o_2+x_2)}{0}.
\]
\par\smallskip\emph{Step 2 (first coherence equation).} By \PaperRef{def-coherent}{Definition}, $o_1+x_1=o_2$.
\par\smallskip\emph{Step 3 (second coherence equation).} By \PaperRef{def-coherent}{Definition}, $o_2+x_2=o_1$.
\par\smallskip\emph{Step 4 (substitution).} Substituting Steps~2 and~3 in Step~1,
\[
D_1\fadd D_2=\fp{o_2+o_1}{0}=\fp{o_1+o_2}{0}. \qedhere
\]
\end{proof}

\begin{corollary}[The signature identity; \lean{delta_sum}]\label{cor-signature}
For all $a,b\in G$,
\[
\Delta(a,b)\fadd\Delta(b,a)=\fp{a+b}{0}.
\]
With \PaperRef{conv-signs}{Convention}, this is the identity $(a-b)+(b-a)=a+b$.
\end{corollary}

\begin{proof}
\par\smallskip\emph{Step 1.} The outputs are $\Delta(a,b)=\fp{a-b}{b}$ and $\Delta(b,a)=\fp{b-a}{a}$; their origins are $b$ and $a$.
\par\smallskip\emph{Step 2.} By \PaperRef{lem-Delta-coherent}{Lemma} they form a coherent pair.
\par\smallskip\emph{Step 3.} By \cref{thm-coherent-sum}, their framed sum is the sum of their origins, $\fp{b+a}{0}=\fp{a+b}{0}$.
\end{proof}

Written as a single chain of equalities in the notation of the calculus,
\[
(a-b)+(b-a)=\fp{a-b}{b}\fadd\fp{b-a}{a}=\fp{\bigl(b+(a-b)\bigr)+\bigl(a+(b-a)\bigr)}{0}=\fp{a+b}{0}.
\]

\begin{corollary}[A single output suffices; \lean{single_output_sum}, \lean{reverse_delta}]\label{cor-single}
For every framed object $D=\fp{x}{o}$, $D\fadd\overline{D}=\fp{2o+x}{0}$. In particular $\Delta(a,b)\fadd\overline{\Delta(a,b)}=\fp{a+b}{0}$.
\end{corollary}

\begin{proof}
The pair $(D,\overline D)$ is coherent, with origins $o$ and $o+x$; by \cref{thm-coherent-sum} the sum is $\fp{o+(o+x)}{0}=\fp{2o+x}{0}$. For $D=\Delta(a,b)$, $o=b$ and $x=a-b$, so $2o+x=a+b$.
\end{proof}

\begin{application}[\PaperRef{thm-coherent-sum}{Theorem} and \PaperRef{cor-signature}{Corollaries} and \PaperNumber{cor-single}]\label{an-B}
For $(a,b)=(7,3)$,
\[
\Delta(7,3)\fadd\Delta(3,7)=\fp{4}{3}\fadd\fp{-4}{7}=\fp{(3+4)+(7-4)}{0}=\fp{10}{0}=\fp{3+7}{0},
\]
whereas the coordinates alone add up to $4+(-4)=0$. With the single output $D=\fp{4}{3}$, \PaperRef{cor-single}{Corollary} gives $D\fadd\overline D=\fp{2\cdot3+4}{0}=\fp{10}{0}$.
\end{application}

\subsection{Proof of \texorpdfstring{\cref{thmC}}{Theorem C}}

\begin{theorem}[The outputs are the coherent pairs; \lean{coherent_iff}, \lean{delta_injective}]\label{thm-outputs}
A pair $(D_1,D_2)$ is coherent if and only if $D_1=\Delta(a,b)$ and $D_2=\Delta(b,a)$ for some $a,b\in G$. The pair $(a,b)$ is then unique: $a=o_2$ and $b=o_1$.
\end{theorem}

\begin{proof}
\par\smallskip\emph{Outputs are coherent.} This is \PaperRef{lem-Delta-coherent}{Lemma}.
\par\smallskip\emph{Coherent pairs are outputs.} Let $(D_1,D_2)$ be coherent and put $a:=o_2$, $b:=o_1$.
\par\smallskip\emph{Step 1.} $\Delta(a,b)=\fp{o_2-o_1}{o_1}$. Its origin is $o_1$, the origin of $D_1$.
\par\smallskip\emph{Step 2.} By coherence $o_1+x_1=o_2$, hence $x_1=o_2-o_1$: the coordinates agree, and $D_1=\Delta(a,b)$.
\par\smallskip\emph{Step 3.} Likewise $\Delta(b,a)=\fp{o_1-o_2}{o_2}$ and $o_2+x_2=o_1$ gives $x_2=o_1-o_2$, so $D_2=\Delta(b,a)$.
\par\smallskip\emph{Uniqueness.} If $\Delta(a,b)=\Delta(a',b')$ and $\Delta(b,a)=\Delta(b',a')$, comparing origins gives $b=b'$ and $a=a'$.
\end{proof}

A pair that is not coherent cannot have been produced by the framed difference function; this gives a check on the outputs.

\begin{application}[\cref{thm-outputs}]\label{an-C}
From the outputs $\fp{4}{3}$ and $\fp{-4}{7}$ alone we read $a=o_2=7$ and $b=o_1=3$. On the other hand, $\fp{4}{3}$ and $\fp{-4}{9}$ do not form a coherent pair, since the first arrives at $3+4=7\neq9$: they are not the two outputs of $\Delta$ for any pair $(a,b)$.
\end{application}

\subsection{The identity for arbitrary framed inputs}
The framed difference function extends to framed inputs: $U\fsub V$ is the output for $U$ and $V$. The identity then holds in full generality.

\begin{theorem}[General identity; \lean{FPos.identity}, \lean{Repere.identity}]\label{thm-general}
For all $U,V\in\Fr(G)$, $(U\fsub V)\fadd(V\fsub U)=U\fadd V$.
\end{theorem}

\begin{proof}
Let $U=(o,x)$ and $V=(p,y)$, and put $u:=o+x$ and $v:=p+y$.
\par\smallskip\emph{Step 1.} $U\fsub V=(v,\ u-v)$ and $V\fsub U=(u,\ v-u)$.
\par\smallskip\emph{Step 2.} These form a coherent pair: $v+(u-v)=u$ and $u+(v-u)=v$.
\par\smallskip\emph{Step 3.} By \cref{thm-coherent-sum}, $(U\fsub V)\fadd(V\fsub U)=\fp{v+u}{0}$.
\par\smallskip\emph{Step 4.} By definition $U\fadd V=\fp{u+v}{0}$, which is the same pair.
\end{proof}

\begin{application}[\cref{thm-general}]\label{an-general}
For $U=\fp{4}{3}$ and $V=\fp{-2}{10}$, with positions $u=7$ and $v=8$, we have $U\fsub V=\fp{-1}{8}$ and $V\fsub U=\fp{1}{7}$; the pair is coherent, since $8-1=7$ and $7+1=8$; and $(U\fsub V)\fadd(V\fsub U)=\fp{8+7}{0}=\fp{15}{0}=U\fadd V$. \Cref{fig-general-uv} shows the general situation.
\end{application}

\begin{figure}[ht]
\centering
\FigGeneralUV
\caption{General framed inputs $U=\fp{x}{o}$ and $V=\fp{y}{p}$, with positions $u=o+x$ and $v=p+y$. The outputs $U\fsub V=\fp{u-v}{v}$ and $V\fsub U=\fp{v-u}{u}$ form a coherent pair, and their framed sum is $\fp{u+v}{0}$.}
\label{fig-general-uv}
\end{figure}

\subsection{Proof of \texorpdfstring{\cref{thmD}}{Theorem D}}

\begin{theorem}[Uniqueness of the framed difference; \lean{fsub_unique}]\label{thm-unique}
Let $S\colon\Fr(G)\times\Fr(G)\to\Fr(G)$. Then $S=\fsub$ if and only if, for all $U,V$,
\textup{(i)} $\orig S(U,V)=\Pos V$, and \textup{(ii)} $\Pos S(U,V)=\Pos U$.
\end{theorem}

\begin{proof}
\par\smallskip\emph{Necessity.} If $S=\fsub$, then (i) and (ii) are \PaperRef{lem-basic}{Lemma}(2).
\par\smallskip\emph{Sufficiency.} Assume (i) and (ii), and fix $U,V$. Write $S(U,V)=(s,z)$.
\par\smallskip\emph{Step 1 (first component).} By (i), $s=\Pos V=\orig(U\fsub V)$.
\par\smallskip\emph{Step 2 (coordinate in terms of position and origin).} For every pair, $z=(s+z)-s=\Pos S(U,V)-\orig S(U,V)$.
\par\smallskip\emph{Step 3 (substitution).} By (ii) and (i), $z=\Pos U-\Pos V=\crd(U\fsub V)$.
\par\smallskip\emph{Step 4 (conclusion).} Both components agree, so $S(U,V)=U\fsub V$. As $U,V$ are arbitrary, $S=\fsub$.
\end{proof}

The framed difference is therefore not an arbitrary choice: it is the only way to move the origin to the position of $V$ without moving the point $U$.

\begin{theorem}[Characterisation of admissible differences; \lean{identity_iff}]\label{thm-charac}
For every binary operation $S$ on $\Fr(G)$, the following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $S(U,V)\fadd S(V,U)=U\fadd V$ for all $U,V$;
\item $\Pos S(U,V)+\Pos S(V,U)=\Pos U+\Pos V$ for all $U,V$.
\end{enumerate}
\end{theorem}

\begin{proof}
\par\smallskip\emph{(a)$\Rightarrow$(b).} Fix $U,V$ and apply $\Pos$ to both sides of (a); by \PaperRef{lem-basic}{Lemma}(3) the left-hand side gives $\Pos S(U,V)+\Pos S(V,U)$ and the right-hand side $\Pos U+\Pos V$.
\par\smallskip\emph{(b)$\Rightarrow$(a).} Fix $U,V$. By definition of $\fadd$ and by (b),
\[
S(U,V)\fadd S(V,U)=\emb\bigl(\Pos S(U,V)+\Pos S(V,U)\bigr)=\emb\bigl(\Pos U+\Pos V\bigr)=U\fadd V. \qedhere
\]
\end{proof}

\begin{application}[\cref{thm-unique,thm-charac}]\label{an-D}
For $U=\emb(7)$ and $V=\emb(3)$, the framed difference $U\fsub V=\fp{4}{3}$ satisfies (i) and (ii): its origin is $3=\Pos V$ and its position is $7=\Pos U$. The ``coordinate-only'' difference $S(U,V):=\emb(\crd U-\crd V)$ gives $S(U,V)=\fp{4}{0}$, with origin $0\neq3$: condition (i) fails. Condition (b) of \cref{thm-charac} fails as well, since $4+(-4)=0\neq10$, and $S(U,V)\fadd S(V,U)=\fp{0}{0}\neq\fp{10}{0}=U\fadd V$; this is the computation of \cref{fig-forget}(a).
\end{application}

\section{The abstract calculus: objects as frames}\label{sec-abstract}

The mechanism of \cref{sec-main} uses only a reconstruction law. We isolate it; the guiding example is that of rectangles (\cref{sec-rectangles}), in which an object is used as the frame for other objects.

\begin{definition}[Frame data]\label{def-framedata}
\emph{Frame data} $\mathbf F=(X,\Lambda,\gadd,D,L,e)$ consist of a set $X$ of \emph{objects}, a set $\Lambda$ of \emph{local data}, a binary operation $\gadd$ on $X$ (\emph{object addition}), a \emph{decoding map} $D\colon X\times\Lambda\to X$, written $D_B(\ell)$, a \emph{localisation map} $L\colon X\times X\to\Lambda$, written $L_B(A)$, and a distinguished \emph{global frame} $e\in X$, subject to the \emph{reconstruction law}
\begin{equation}\label{eq-reconstruction}
D_B\bigl(L_B(A)\bigr)=A\qquad\text{for all } A,B\in X .
\end{equation}
\end{definition}

A \emph{representation} is a pair $P=(B,\ell)\in X\times\Lambda$, read as ``local data $\ell$ in the frame $B$''. We set
\begin{align*}
\dec(P)&:=D_B(\ell), & \can(A)&:=\bigl(e,\ L_e(A)\bigr),\\
\Delta_{\mathbf F}(A,B)&:=\bigl(B,\ L_B(A)\bigr), & P\fadd Q&:=\can\bigl(\dec P\gadd\dec Q\bigr).
\end{align*}
The output $\Delta_{\mathbf F}(A,B)$ is the object $A$ expressed in the frame of $B$; it stores its frame $B$. Two representations $P$, $Q$ form a \emph{coherent pair} if $\dec P$ is the frame of $Q$ and $\dec Q$ is the frame of $P$. More generally, for representations $P,Q$ we write $P\fsub Q:=\bigl(\dec Q,\ L_{\dec Q}(\dec P)\bigr)$ and, for $B\in X$, $\rb(P,B):=\bigl(B,\ L_B(\dec P)\bigr)$.

\begin{lemma}\label{lem-abstract}
For all representations $P,Q$ and objects $A,B$: $\dec\Delta_{\mathbf F}(A,B)=A$, $\dec(P\fsub Q)=\dec P$, $\dec(\can A)=A$ and $\dec\rb(P,B)=\dec P$. In particular $\bigl(\Delta_{\mathbf F}(A,B),\Delta_{\mathbf F}(B,A)\bigr)$ is a coherent pair.
\end{lemma}

\begin{proof}
Each statement is an instance of~\eqref{eq-reconstruction}:
\begin{align*}
\dec\Delta_{\mathbf F}(A,B)&=D_B\bigl(L_B(A)\bigr)=A,\\
\dec(P\fsub Q)&=D_{\dec Q}\bigl(L_{\dec Q}(\dec P)\bigr)=\dec P,\\
\dec(\can A)&=D_e\bigl(L_e(A)\bigr)=A,\\
\dec\rb(P,B)&=D_B\bigl(L_B(\dec P)\bigr)=\dec P.
\end{align*}
The frame of $\Delta_{\mathbf F}(B,A)$ is $A=\dec\Delta_{\mathbf F}(A,B)$, and the frame of $\Delta_{\mathbf F}(A,B)$ is $B=\dec\Delta_{\mathbf F}(B,A)$.
\end{proof}

\begin{theorem}[\cref{thmE}; \lean{FrameData.delta_sum}]\label{thm-abstract}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every coherent pair $(P,Q)$ with frames $B_P$ and $B_Q$, $P\fadd Q=\can(B_Q\gadd B_P)$.
\item For all objects $A,B$, $\Delta_{\mathbf F}(A,B)\fadd\Delta_{\mathbf F}(B,A)=\can(A\gadd B)$.
\item For all representations $P,Q,R$ and objects $B,C$: $(P\fsub Q)\fadd(Q\fsub P)=P\fadd Q$, $(P\fsub Q)\fadd R=P\fadd R$ and $\rb(P,B)\fadd\rb(Q,C)=P\fadd Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
\par\smallskip (1) \emph{Step 1.} By definition $P\fadd Q=\can(\dec P\gadd\dec Q)$.
\emph{Step 2.} By coherence $\dec P=B_Q$ and $\dec Q=B_P$.
\emph{Step 3.} Hence $P\fadd Q=\can(B_Q\gadd B_P)$.
\par\smallskip (2) By \PaperRef{lem-abstract}{Lemma} the outputs form a coherent pair with frames $B$ and $A$; by (1) their sum is $\can(A\gadd B)$.
\par\smallskip (3) Each left-hand side equals $\can$ applied to the object sum of decoded representations, and \PaperRef{lem-abstract}{Lemma} shows that the decoded representations are the same on both sides.
\end{proof}

No property of $\gadd$ is used.

\subsection{Points as frame data}\label{sec-points-instance}
Take $X=\Lambda=G$, $\gadd=+$, $D_o(x)=o+x$, $L_o(a)=a-o$ and $e=0$. The reconstruction law is $o+(a-o)=a$, a representation $(o,x)$ is a framed position, $\dec=\Pos$, $\Delta_{\mathbf F}(a,b)=(b,a-b)=\Delta(a,b)$, and the abstract operations coincide with those of \cref{sec-framed} (\lean{pointFrames_fsub_eq}, \lean{pointFrames_fadd_eq}). Hence \cref{thmB} is a special case of \cref{thm-abstract}.

\subsection{Group frames}\label{sec-group-frames}
Let $H$ be a group (written multiplicatively) and $\gadd$ any binary operation on $H$. Take $X=\Lambda=H$, $D_B(\ell)=B\ell$, $L_B(A)=B^{-1}A$ and $e=1$. The reconstruction law is $B(B^{-1}A)=A$, and the output $\Delta_{\mathbf F}(A,B)=(B,B^{-1}A)$ is the relative transformation from $B$ to $A$, the object of the compound-transform rule of robotics \cite[Chapter~2]{Craig2005}. The additive group $G$ is the commutative special case; rectangles form a non-commutative example in which the frame law (composition) and the object addition (Minkowski sum) are different operations.

\section{Rectangles as frames}\label{sec-rectangles}

\subsection{Rectangles and their affine maps}\label{sec-rect-maps}

\begin{definition}\label{def-rect}
A \emph{rectangle} is a triple $R=(c,w,h)$ with \emph{corner} $c=(c_1,c_2)\in\R^2$, \emph{width} $w>0$ and \emph{height} $h>0$. Its \emph{region} is
\[
\Region(R):=[c_1,c_1+w]\times[c_2,c_2+h]\subset\R^2 .
\]
We write $\Rect$ for the set of rectangles and $\square:=((0,0),1,1)$ for the \emph{unit square}.
\end{definition}

Each rectangle defines a frame of the plane: its corner is the origin and its sides are the units (\cref{fig-rect-frame}). The passage between local and global coordinates is
\[
\varphi_R(\xi,\eta):=(c_1+w\xi,\ c_2+h\eta),\qquad \varphi_R^{-1}(x,y)=\Bigl(\frac{x-c_1}{w},\ \frac{y-c_2}{h}\Bigr).
\]

\begin{figure}[ht]
\centering
\FigRectFrame
\caption{A rectangle $B$ as a frame. Its corner $c$ is the origin and its sides $w$, $h$ are the units. The affine map $\varphi_B$ sends the unit square $\square$ of the local frame $(\xi,\eta)$ onto the region of $B$ in the global frame $(x,y)$; $\varphi_B^{-1}$ goes back.}
\label{fig-rect-frame}
\end{figure}

\begin{lemma}[\lean{toLocal_toGlobal}, \lean{box_eq_image}]\label{lem-phi}
For every rectangle $R$ and $p\in\R^2$: $\varphi_R^{-1}(\varphi_R(p))=p$, and $p\in\Region(R)$ if and only if $\varphi_R^{-1}(p)\in\Region(\square)=[0,1]^2$.
\end{lemma}

\begin{proof}
\par\smallskip For the first claim: $\bigl((c_1+w\xi)-c_1\bigr)/w=w\xi/w=\xi$ since $w\neq 0$, and similarly for the second coordinate.
\par\smallskip For the second claim: since $w>0$, the inequalities $c_1\le x\le c_1+w$ are equivalent to $0\le (x-c_1)/w\le 1$, and similarly with $h>0$.
\end{proof}

\begin{application}[\PaperRef{lem-phi}{Lemma}]\label{an-phi}
In all numerical applications for rectangles, $A=((0,0),3,2)$ and $B=((2,1),\tfrac32,4)$, so that $\Region(A)=[0,3]\times[0,2]$ and $\Region(B)=[2,\tfrac72]\times[1,5]$. For $p=(\tfrac94,\tfrac32)$,
\[
\varphi_B^{-1}(p)=\Bigl(\frac{9/4-2}{3/2},\ \frac{3/2-1}{4}\Bigr)=\Bigl(\frac16,\ \frac18\Bigr)\in[0,1]^2,
\]
so $p\in\Region(B)$ by \PaperRef{lem-phi}{Lemma}; directly, $2\le\tfrac94\le\tfrac72$ and $1\le\tfrac32\le5$.
\end{application}

\begin{definition}[Localisation and decoding]\label{def-LD}
For $A=(a,w_A,h_A)$, $B=(b,w_B,h_B)\in\Rect$ and local data $\ell=(k,\lambda,\mu)$ with $k\in\R^2$, $\lambda,\mu>0$, set
\begin{align*}
L_B(A)&:=\Bigl(\Bigl(\frac{a_1-b_1}{w_B},\ \frac{a_2-b_2}{h_B}\Bigr),\ \frac{w_A}{w_B},\ \frac{h_A}{h_B}\Bigr),\\
D_B(\ell)&:=\bigl((b_1+w_Bk_1,\ b_2+h_Bk_2),\ w_B\lambda,\ h_B\mu\bigr).
\end{align*}
The output of the difference function is $\Delta(A,B):=(B,L_B(A))$: the rectangle $A$ expressed in the frame of $B$, together with that frame.
\end{definition}

\begin{proposition}[Affine meaning; \lean{toGlobal_globalize}, \lean{toGlobal_localize}]\label{prop-affine}
For all $A,B,\ell\in\Rect$:
\[
\varphi_{D_B(\ell)}=\varphi_B\circ\varphi_\ell,\qquad \varphi_{L_B(A)}=\varphi_B^{-1}\circ\varphi_A .
\]
\end{proposition}

\begin{proof}
\par\smallskip Let $p=(p_1,p_2)$. The first coordinate of $\varphi_{D_B(\ell)}(p)$ is
\[
(b_1+w_Bk_1)+w_B\lambda\,p_1=b_1+w_B(k_1+\lambda\,p_1),
\]
which is the first coordinate of $\varphi_B(\varphi_\ell(p))$.
\par\smallskip The first coordinate of $\varphi_{L_B(A)}(p)$ is
\[
\frac{a_1-b_1}{w_B}+\frac{w_A}{w_B}p_1=\frac{(a_1+w_Ap_1)-b_1}{w_B},
\]
which is the first coordinate of $\varphi_B^{-1}(\varphi_A(p))$.
\par\smallskip The second coordinates are treated identically with $h$ in place of $w$.
\end{proof}

\begin{application}[\PaperRef{prop-affine}{Proposition}]\label{an-inverse}
The inverse of $B$ for composition is
\[
B^{-1}=L_B(\square)=\Bigl(\Bigl(\frac{0-2}{3/2},\ \frac{0-1}{4}\Bigr),\ \frac{1}{3/2},\ \frac14\Bigr)=\Bigl(\Bigl(-\frac43,-\frac14\Bigr),\ \frac23,\ \frac14\Bigr),
\]
and $D_B(B^{-1})=\bigl((2-2,\ 1-1),\ \tfrac32\cdot\tfrac23,\ 4\cdot\tfrac14\bigr)=((0,0),1,1)=\square$.
\end{application}

Since $R\mapsto\varphi_R$ is injective, \PaperRef{prop-affine}{Proposition} identifies $\Rect$, with the law $(B,\ell)\mapsto D_B(\ell)$, with the group of maps $p\mapsto c+\operatorname{diag}(w,h)\,p$ ($w,h>0$) under composition; the neutral element is $\square$ and the inverse of $R$ is $L_R(\square)=\bigl((-c_1/w,-c_2/h),1/w,1/h\bigr)$. Rectangles are therefore an instance of the group frames of \cref{sec-group-frames}.

\subsection{Exact reconstruction}

\begin{theorem}[Reconstruction law for rectangles; \lean{globalize_localize}]\label{thm-rect-reconstruction}
For all $A,B\in\Rect$, $D_B\bigl(L_B(A)\bigr)=A$. Moreover $L_B(B)=\square$.
\end{theorem}

\begin{proof}
Write $A=((a_1,a_2),w_A,h_A)$ and $B=((b_1,b_2),w_B,h_B)$.
\par\smallskip\emph{Step 1 (localise).} By \PaperRef{def-LD}{Definition}, $L_B(A)=(k,\lambda,\mu)$ with
\[
k_1=\frac{a_1-b_1}{w_B},\quad k_2=\frac{a_2-b_2}{h_B},\quad \lambda=\frac{w_A}{w_B},\quad \mu=\frac{h_A}{h_B}.
\]
\par\smallskip\emph{Step 2 (decode the corner, first coordinate).} Since $w_B\neq0$,
\[
b_1+w_Bk_1=b_1+w_B\cdot\frac{a_1-b_1}{w_B}=b_1+(a_1-b_1)=a_1 .
\]
\par\smallskip\emph{Step 3 (decode the corner, second coordinate).} Since $h_B\neq0$, $b_2+h_Bk_2=b_2+(a_2-b_2)=a_2$.
\par\smallskip\emph{Step 4 (decode the width).} $w_B\lambda=w_B\cdot\dfrac{w_A}{w_B}=w_A$.
\par\smallskip\emph{Step 5 (decode the height).} $h_B\mu=h_B\cdot\dfrac{h_A}{h_B}=h_A$.
\par\smallskip\emph{Step 6 (conclusion).} By Steps~2--5, $D_B(L_B(A))=((a_1,a_2),w_A,h_A)=A$: the corner and both dimensions are recovered.
\par\smallskip For $L_B(B)$: its corner is $\bigl((b_1-b_1)/w_B,(b_2-b_2)/h_B\bigr)=(0,0)$ and its sides are $w_B/w_B=1$ and $h_B/h_B=1$; hence $L_B(B)=\square$.
\end{proof}

\begin{application}[\cref{thm-rect-reconstruction}]\label{an-rect}
With $A=((0,0),3,2)$ and $B=((2,1),\tfrac32,4)$:
\par\smallskip\emph{Step 1 (output $\Delta(A,B)$).} Frame $B$, local data 
\[
L_B(A)=\Bigl(\Bigl(\dfrac{0-2}{3/2},\ \dfrac{0-1}{4}\Bigr),\ \dfrac{3}{3/2},\ \dfrac24\Bigr)=\Bigl(\Bigl(-\dfrac43,-\dfrac14\Bigr),\ 2,\ \dfrac12\Bigr).
\]
\par\smallskip\emph{Step 2 (output $\Delta(B,A)$).} Frame $A$, local data 
\[
L_A(B)=\Bigl(\Bigl(\dfrac{2-0}{3},\ \dfrac{1-0}{2}\Bigr),\ \dfrac{3/2}{3},\ \dfrac42\Bigr)=\Bigl(\Bigl(\dfrac23,\dfrac12\Bigr),\ \dfrac12,\ 2\Bigr).
\]
\par\smallskip\emph{Step 3 (decoding).} In $B$: corner $\bigl(2+\tfrac32\cdot(-\tfrac43),\ 1+4\cdot(-\tfrac14)\bigr)=(0,0)$, sides $\tfrac32\cdot2=3$ and $4\cdot\tfrac12=2$: this is $A$, the frame of the second output. In $A$: corner $\bigl(3\cdot\tfrac23,\ 2\cdot\tfrac12\bigr)=(2,1)$, sides $3\cdot\tfrac12=\tfrac32$ and $2\cdot2=4$: this is $B$, the frame of the first output. The pair is coherent.
\par\smallskip\emph{Step 4 (local data alone).} Adding the local data without their frames gives the corner $\bigl(-\tfrac23,\tfrac14\bigr)$ and the sides $\tfrac52$ and $\tfrac52$, which describe none of the rectangles involved; this is the two-dimensional analogue of $4+(-4)=0$.
\end{application}

\begin{figure}[ht]
\centering
\FigAinB
\caption{A rectangle $A$ read in the frame of a rectangle $B$. The dotted lines $\xi=\text{const}$ and $\eta=\text{const}$ of the frame of $B$ are spaced by $w_B$ and $h_B$ and start at the corner $b$. In this frame the corner $a$ of $A$ has coordinates $\bigl(\frac{a_1-b_1}{w_B},\frac{a_2-b_2}{h_B}\bigr)$ and the sides of $A$ measure $\frac{w_A}{w_B}$ and $\frac{h_A}{h_B}$ units.}
\label{fig-a-in-b}
\end{figure}

\subsection{Object addition: the Minkowski sum}\label{sec-minkowski}
For $A,B\in\Rect$ define $A\gadd B:=\bigl(a+b,\ w_A+w_B,\ h_A+h_B\bigr)$. For subsets $K,M\subset\R^2$ the Minkowski sum is $K+M:=\{p+q: p\in K,\ q\in M\}$ \cite{Minkowski1903}, \cite[Section~3.1]{Schneider2014}.

\begin{proposition}[\lean{add_mem_box_geomAdd}, \lean{exists_decomp_box_geomAdd}]\label{prop-minkowski}
For all $A,B\in\Rect$, $\Region(A\gadd B)=\Region(A)+\Region(B)$.
\end{proposition}

\begin{proof}
Both regions are products of intervals, so it suffices to treat the first coordinate; the second is identical with heights.
\par\smallskip\emph{Inclusion $\supseteq$.} If $a_1\le p_1\le a_1+w_A$ and $b_1\le q_1\le b_1+w_B$, adding gives $a_1+b_1\le p_1+q_1\le (a_1+b_1)+(w_A+w_B)$.
\par\smallskip\emph{Inclusion $\subseteq$.} Let $a_1+b_1\le r_1\le a_1+b_1+w_A+w_B$ and set $\sigma:=r_1-a_1-b_1\in[0,w_A+w_B]$. Put $m:=\min(\sigma,w_A)$, $p_1:=a_1+m$ and $q_1:=r_1-p_1=b_1+(\sigma-m)$. Then:
\par\smallskip (i) $0\le m\le w_A$, because $\sigma\ge0$ and $w_A>0$; hence $a_1\le p_1\le a_1+w_A$;
\par\smallskip (ii) $\sigma-m\ge 0$, because $m\le\sigma$; hence $q_1\ge b_1$;
\par\smallskip (iii) $\sigma-m\le w_B$: indeed $\sigma-w_B\le w_A$, and $\sigma-w_B\le\sigma$ because $w_B>0$, so $\sigma-w_B\le\min(\sigma,w_A)=m$; hence $q_1\le b_1+w_B$;
\par\smallskip (iv) $p_1+q_1=r_1$ by construction.
\par\smallskip Doing the same in the second coordinate yields $p\in\Region(A)$ and $q\in\Region(B)$ with $p+q=r$.
\end{proof}

\begin{application}[\PaperRef{prop-minkowski}{Proposition}]\label{an-minkowski}
We have $A\gadd B=((2,1),\tfrac92,6)$ and $\Region(A\gadd B)=[2,\tfrac{13}{2}]\times[1,7]$. The point $r=(5,4)$ lies in it; following the proof of \PaperRef{prop-minkowski}{Proposition}:
\par\smallskip\emph{First coordinate.} $\sigma=5-0-2=3$, $m=\min(3,3)=3$, $p_1=0+3=3$ and $q_1=5-3=2$.
\par\smallskip\emph{Second coordinate.} $\sigma'=4-0-1=3$, $m'=\min(3,2)=2$, $p_2=0+2=2$ and $q_2=4-2=2$.
\par\smallskip\emph{Check.} $p=(3,2)\in\Region(A)$, $q=(2,2)\in\Region(B)$ and $p+q=(5,4)=r$.
\end{application}

\begin{figure}[ht]
\centering
\FigMinkowski
\caption{Minkowski sum of two rectangles $A$ (corner $a$) and $B$ (corner $b$). The dashed rectangle $A\oplus B$ has corner $a+b$ and sides $w_A+w_B$, $h_A+h_B$. A point $p$ of $A$ and a point $q$ of $B$ are drawn as position vectors from the global origin $O$; their sum $r=p+q$, obtained by the parallelogram rule (dotted arrows), lies in $A\oplus B$, and every point of $A\oplus B$ arises in this way.}
\label{fig-minkowski}
\end{figure}

\subsection{The sum of the two outputs}
The data $(\Rect,\Rect,\gadd,D,L,\square)$ are frame data in the sense of \PaperRef{def-framedata}{Definition}, by \cref{thm-rect-reconstruction}.

\begin{theorem}[\cref{thmF}; \lean{rect_delta_sum}, \lean{rect_identity}]\label{thm-rect-identity}
For all rectangles $A,B$,
\[
\Delta(A,B)\fadd\Delta(B,A)=\can(A\gadd B),
\]
and the region of $A\gadd B$ is the Minkowski sum $\Region(A)+\Region(B)$. More generally, $(P\fsub Q)\fadd(Q\fsub P)=P\fadd Q$ for all representations $P,Q$ of rectangles.
\end{theorem}

\begin{proof}
\par\smallskip\emph{Step 1 (frames stored in the outputs).} $\Delta(A,B)$ has frame $B$ and $\Delta(B,A)$ has frame $A$.
\par\smallskip\emph{Step 2 (coherence).} By \cref{thm-rect-reconstruction}, decoding $\Delta(A,B)$ gives $A$, the frame of $\Delta(B,A)$, and decoding $\Delta(B,A)$ gives $B$, the frame of $\Delta(A,B)$.
\par\smallskip\emph{Step 3 (sum).} By \cref{thm-abstract}(1), the framed sum is $\can(A\gadd B)$, computed from the two frames stored in the outputs.
\par\smallskip\emph{Step 4 (geometry).} \PaperRef{prop-minkowski}{Proposition} identifies $\Region(A\gadd B)$ with the Minkowski sum.
\par\smallskip The general statement is \cref{thm-abstract}(3).
\end{proof}

\begin{application}[\cref{thm-rect-identity}]\label{an-rectsum}
By \PaperRef{an-rect}{numerical application}, the two outputs are $\bigl(B,((-\tfrac43,-\tfrac14),2,\tfrac12)\bigr)$ and $\bigl(A,((\tfrac23,\tfrac12),\tfrac12,2)\bigr)$, and they decode to $A$ and $B$. Their framed sum is $\can(A\gadd B)=\bigl(\square,\ ((2,1),\tfrac92,6)\bigr)$, whose region is the Minkowski sum $[0,3]\times[0,2]+[2,\tfrac72]\times[1,5]=[2,\tfrac{13}{2}]\times[1,7]$.
\end{application}

\section{Special numerical cases}\label{sec-special}

This section treats a few special numerical cases. In each case only the outputs of the difference function are used; the pair $(a,b)$ is recalled afterwards, for comparison only. All values have been recomputed in exact rational arithmetic.

\subsection{Outputs only}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cccc@{}}
\toprule
Output $D_1$ & Output $D_2$ & Coherence & $D_1\fadd D_2=\fp{o_1+o_2}{0}$\\
\midrule
$\fp{4}{3}$ & $\fp{-4}{7}$ & $3+4=7$, $7-4=3$ & $\fp{10}{0}$\\
$\fp{4}{5}$ & $\fp{-4}{9}$ & $5+4=9$, $9-4=5$ & $\fp{14}{0}$\\
$\fp{-3}{5}$ & $\fp{3}{2}$ & $5-3=2$, $2+3=5$ & $\fp{7}{0}$\\
$\fp{-\tfrac{21}{2}}{8}$ & $\fp{\tfrac{21}{2}}{-5/2}$ & $8-\tfrac{21}{2}=-\tfrac52$, $-\tfrac52+\tfrac{21}{2}=8$ & $\fp{\tfrac{11}{2}}{0}$\\
$\fp{3}{-5}$ & $\fp{-3}{-2}$ & $-5+3=-2$, $-2-3=-5$ & $\fp{-7}{0}$\\
\bottomrule
\end{tabular}
\caption{Outputs of the framed difference function and their framed sum. The first two rows have the same coordinates $4$ and $-4$, but different origins, hence different sums; ordinary differences cannot distinguish them (\cref{thm-impossible}).}
\label{tab-outputs}
\end{table}

\begin{example}[Comparison with the hidden pairs]\label{ex-hidden}
The rows of \cref{tab-outputs} come from $(a,b)=(7,3)$, $(9,5)$, $(2,5)$, $(-\tfrac52,8)$ and $(-2,-5)$; in each case the framed sum equals $a+b$, in accordance with \cref{thm-outputs}, which recovers $a=o_2$ and $b=o_1$.
\end{example}

\subsection{The case \texorpdfstring{$b=-a$}{b=-a}}

\begin{example}[$a=6$, $b=-6$]\label{ex-zero}
\par\smallskip\emph{Step 1.} The outputs are $\Delta(6,-6)=\fp{12}{-6}$ and $\Delta(-6,6)=\fp{-12}{6}$.
\par\smallskip\emph{Step 2.} Coherence: $-6+12=6$ and $6-12=-6$.
\par\smallskip\emph{Step 3.} The framed sum is the sum of the origins, $\fp{-6+6}{0}=\fp{0}{0}$.
\par\smallskip\emph{Step 4.} The ordinary outputs give $12+(-12)=0$ as well. By \PaperRef{prop-cancel}{Proposition}, this is the only situation in which the two computations agree; the general case is drawn in \cref{fig-special}(a).
\end{example}

\subsection{The case \texorpdfstring{$a=b$}{a=b}}

\begin{example}[$a=b=5$]\label{ex-self}
The two outputs are equal: $\Delta(5,5)=\fp{0}{5}$. Its coordinate is $0$, but its origin is $5$; the pair is coherent ($5+0=5$) and the framed sum is $\fp{5+5}{0}=\fp{10}{0}$. A zero displacement does not mean being at the point zero; see \cref{fig-special}(b).
\end{example}

\begin{figure}[ht]
\centering
\FigSpecial
\caption{Special cases. (a) $b=-a$: the outputs $\fp{2a}{-a}$ and $\fp{-2a}{a}$ have origins $-a$ and $a$; their framed sum is $\fp{0}{0}$, which coincides with the ordinary result. (b) $b=a$: the output $\fp{0}{a}$ has coordinate $0$ but origin $a$, and the framed sum of the two outputs is $\fp{2a}{0}$.}
\label{fig-special}
\end{figure}

\subsection{Even and odd integers}

\begin{proposition}\label{prop-parity}
Let $p=2n$ be even and $i=2m+1$ odd, with $n,m\in\Z$. Then
\begin{enumerate}[label=\textup{(\arabic*)}]
\item with ordinary differences, $\delta(p,i)+\delta(i,p)=0\neq p+i$;
\item with the framed difference function over $G=\Z$, $\Delta(p,i)\fadd\Delta(i,p)=\fp{2(n+m)+1}{0}=\fp{p+i}{0}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\par\smallskip (1) The sum is $0$ by \PaperRef{prop-cancel}{Proposition}, while $p+i=2(n+m)+1$ is odd, hence nonzero.
\par\smallskip (2) \emph{Step 1.} $\Delta(p,i)=\fp{2(n-m)-1}{2m+1}$ and $\Delta(i,p)=\fp{2(m-n)+1}{2n}$.
\par\smallskip\emph{Step 2.} Their origins are $2m+1$ and $2n$.
\par\smallskip\emph{Step 3.} By \cref{thm-coherent-sum}, the framed sum is $\fp{(2m+1)+2n}{0}=\fp{2(n+m)+1}{0}$.
\end{proof}

For an even and an odd integer the identity is therefore \emph{never} true with ordinary differences and \emph{always} true with framed outputs. For $p=4$ and $i=5$: $\Delta(4,5)=\fp{-1}{5}$, $\Delta(5,4)=\fp{1}{4}$, and $\fp{-1}{5}\fadd\fp{1}{4}=\fp{5+4}{0}=\fp{9}{0}$.

\subsection{Vectors of the plane and of space}

\begin{example}[$G=\R^2$]\label{ex-plane}
For $a=(1,3)$ and $b=(4,1)$ the outputs are $\Delta(a,b)=\fp{(-3,2)}{(4,1)}$ and $\Delta(b,a)=\fp{(3,-2)}{(1,3)}$; the general situation is drawn in \cref{fig-plane}. Coherence holds componentwise, $(4,1)+(-3,2)=(1,3)$ and $(1,3)+(3,-2)=(4,1)$, and the framed sum is the sum of the origins, $\fp{(5,4)}{0}$, whereas the coordinates add up to $(0,0)$.
\end{example}

\begin{figure}[ht]
\centering
\FigPlane
\caption{Outputs for two vectors $a$, $b$ of the plane. The output $\fp{a-b}{b}$ starts at its origin $b$ and ends at $a$; the output $\fp{b-a}{a}$ starts at $a$ and ends at $b$. The points $a$ and $b$ are joined to the global origin $O$ by their position vectors; the framed sum $\fp{a+b}{0}$ is the fourth vertex of the parallelogram built on $O$, $a$, $b$.}
\label{fig-plane}
\end{figure}

\begin{example}[$G=\R^3$]\label{ex-space}
For $a=(1,2,3)$ and $b=(4,0,-1)$ the outputs are $\fp{(-3,2,4)}{(4,0,-1)}$ and $\fp{(3,-2,-4)}{(1,2,3)}$; their framed sum is the sum of the origins, $\fp{(5,2,2)}{0}$.
\end{example}

\subsection{A rectangle in its own frame}

\begin{example}[$B=A$]\label{ex-rect-self}
For $A=((0,0),3,2)$, the output is $\Delta(A,A)=(A,L_A(A))=(A,\square)$: in its own frame, a rectangle is the unit square (\lean{localize_self}). The framed sum of the two equal outputs is $\can(A\gadd A)=\bigl(\square,((0,0),6,4)\bigr)$, with region $[0,6]\times[0,4]$; this is the analogue of the case $a=b$.
\end{example}

\section{Lean formalisation}\label{sec-lean}

The main results of this article are formalised in Lean~4 \cite{deMouraUllrich2021} with the Mathlib library \cite{mathlib2020}, and checked with Lean~4.34.1 and Mathlib~v4.34.1. The development consists of two files \cite{TsigbeLean2026}, \lean{ReperesRectangles.lean} (19 theorems) and \lean{AffineFramedPositions.lean} (54 theorems). It covers every numbered statement of \cref{sec-problem,sec-framed,sec-function,sec-algebra,sec-main,sec-abstract,sec-rectangles}, with the exceptions listed in \PaperRef{app-lean-diff}{Appendix}. It contains no \lean{sorry}, declares no axiom, and uses no axioms other than \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The checks are described in \PaperRef{app-lean-checks}{Appendix}, and \cref{tab-lean} gives, for each statement of the article, the corresponding Lean theorems.

\Cref{tab-lean-code} prints the definitions and the statements of the main theorems, so that a reader can check that they correctly formalise the statements of this paper. The left column gives the statement of the article; the right column gives the Lean code, taken line by line from the file \lean{AffineFramedPositions.lean}. The proofs are omitted, each one replaced by \texttt{\ldots}, and so are the documentation comments. The file begins by importing four modules of Mathlib and nothing else; the lines in the first row of the table open the namespaces. The correspondence between the symbols of the article and the Lean names is given in \cref{tab-symbols-lean}.

\begingroup
\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}p{0.72\textwidth}@{}}
\caption{Definitions and main statements in Lean. Every line of code is taken from the file \lean{AffineFramedPositions.lean}; the proofs are replaced by \texttt{\ldots}.}\label{tab-lean-code}\\
\toprule
Statement of the article & Lean code \\
\midrule
\endfirsthead
\toprule
Statement of the article & Lean code (\emph{continued}) \\
\midrule
\endhead
\bottomrule
\endfoot
File header & 
\begin{lstlisting}[style=leancell]
import Mathlib.Basic.Real.Basic
import Mathlib.Tactic.Abel
import Mathlib.Tactic.Ring
import Mathlib.Tactic.Linarith
noncomputable section
namespace AffineFramedPositions
namespace FPos
variable {G : Type*} [AddCommGroup G]
\end{lstlisting}
 \\
\midrule
\PaperRef{def-framed}{Definition} & 
\begin{lstlisting}[style=leancell]
@[ext] structure FPos (G : Type*) where
  origin : G
  coord : G
\end{lstlisting}
 \\
\midrule
\PaperRef{def-pos}{Definition}: $\Pos$, $\emb$ & 
\begin{lstlisting}[style=leancell]
def pos (U : FPos G) : G := U.origin + U.coord
def emb (a : G) : FPos G := ⟨0, a⟩
\end{lstlisting}
 \\
\midrule
\PaperRef{def-ops}{Definition}: $\fsub$, $\fadd$ & 
\begin{lstlisting}[style=leancell]
def fsub (U V : FPos G) : FPos G := ⟨pos V, pos U - pos V⟩
def fadd (U V : FPos G) : FPos G := emb (pos U + pos V)
\end{lstlisting}
 \\
\midrule
\PaperRef{def-Delta}{Definition}: $\Delta$ & 
\begin{lstlisting}[style=leancell]
def delta (a b : G) : FPos G := fsub (emb a) (emb b)
\end{lstlisting}
 \\
\midrule
\PaperRef{def-coherent}{Definition} & 
\begin{lstlisting}[style=leancell]
def Coherent (D₁ D₂ : FPos G) : Prop := pos D₁ = D₂.origin ∧ pos D₂ = D₁.origin
\end{lstlisting}
 \\
\midrule
\Cref{thmA} & 
\begin{lstlisting}[style=leancell]
theorem no_function_of_differences :
    (∃ φ : G → G → G, ∀ a b : G, φ (a - b) (b - a) = a + b) ↔ ∀ g : G, g + g = 0 := …
\end{lstlisting}
 \\
\midrule
\Cref{thmB} & 
\begin{lstlisting}[style=leancell]
theorem coherent_sum (D₁ D₂ : FPos G) (h : Coherent D₁ D₂) :
    fadd D₁ D₂ = emb (D₁.origin + D₂.origin) := …
theorem delta_sum (a b : G) : fadd (delta a b) (delta b a) = emb (a + b) := …
\end{lstlisting}
 \\
\midrule
\Cref{thmC} & 
\begin{lstlisting}[style=leancell]
theorem coherent_iff (D₁ D₂ : FPos G) :
    Coherent D₁ D₂ ↔ ∃ a b, D₁ = delta a b ∧ D₂ = delta b a := …
theorem delta_injective (a b a' b' : G)
    (h : delta a b = delta a' b' ∧ delta b a = delta b' a') : a = a' ∧ b = b' := …
\end{lstlisting}
 \\
\midrule
\Cref{thmD} & 
\begin{lstlisting}[style=leancell]
theorem fsub_unique (S : FPos G → FPos G → FPos G)
    (h1 : ∀ U V, (S U V).origin = pos V) (h2 : ∀ U V, pos (S U V) = pos U) :
    S = fsub := …
\end{lstlisting}
 \\
\midrule
\PaperRef{def-framedata}{Definition} & 
\begin{lstlisting}[style=leancell]
structure FrameData (X Λ : Type*) where
  oplus : X → X → X
  decode : X → Λ → X
  localize : X → X → Λ
  unit : X
  reconstruct : ∀ B A, decode B (localize B A) = A
\end{lstlisting}
 \\
\midrule
$\dec$, $\can$, $\fadd$, $\Delta_{\mathbf F}$, coherent pair & 
\begin{lstlisting}[style=leancell]
def dec (P : X × Λ) : X := F.decode P.1 P.2
def can (A : X) : X × Λ := (F.unit, F.localize F.unit A)
def fadd (P Q : X × Λ) : X × Λ := F.can (F.oplus (F.dec P) (F.dec Q))
def delta (A B : X) : X × Λ := (B, F.localize B A)
def Coherent (P Q : X × Λ) : Prop := F.dec P = Q.1 ∧ F.dec Q = P.1
\end{lstlisting}
 \\
\midrule
\Cref{thmE} & 
\begin{lstlisting}[style=leancell]
theorem coherent_sum (P Q : X × Λ) (h : F.Coherent P Q) :
    F.fadd P Q = F.can (F.oplus Q.1 P.1) := …
theorem delta_sum (A B : X) :
    F.fadd (F.delta A B) (F.delta B A) = F.can (F.oplus A B) := …
\end{lstlisting}
 \\
\midrule
\PaperRef{def-rect}{Definition}: rectangles & 
\begin{lstlisting}[style=leancell]
@[ext] structure Rectangle where
  corner : Vec2
  width : ℝ
  height : ℝ
  width_pos : 0 < width
  height_pos : 0 < height
\end{lstlisting}
 \\
\midrule
$\varphi_R$, $\varphi_R^{-1}$ & 
\begin{lstlisting}[style=leancell]
def toGlobal (R : Rectangle) (p : Vec2) : Vec2 :=
  (R.corner.1 + R.width * p.1, R.corner.2 + R.height * p.2)

def toLocal (R : Rectangle) (p : Vec2) : Vec2 :=
  ((p.1 - R.corner.1) / R.width, (p.2 - R.corner.2) / R.height)
\end{lstlisting}
 \\
\midrule
$\square$ and $A\gadd B$ & 
\begin{lstlisting}[style=leancell]
def unitFrame : Rectangle := ⟨(0, 0), 1, 1, zero_lt_one, zero_lt_one⟩
def geomAdd (A B : Rectangle) : Rectangle :=
  ⟨A.corner + B.corner, A.width + B.width, A.height + B.height,
    add_pos A.width_pos B.width_pos, add_pos A.height_pos B.height_pos⟩
\end{lstlisting}
 \\
\midrule
\PaperRef{def-LD}{Definition}: $L_B$, $D_B$ & 
\begin{lstlisting}[style=leancell]
def localize (B A : Rectangle) : Rectangle :=
  ⟨toLocal B A.corner, A.width / B.width, A.height / B.height,
    div_pos A.width_pos B.width_pos, div_pos A.height_pos B.height_pos⟩

def globalize (B L : Rectangle) : Rectangle :=
  ⟨toGlobal B L.corner, B.width * L.width, B.height * L.height,
    mul_pos B.width_pos L.width_pos, mul_pos B.height_pos L.height_pos⟩
\end{lstlisting}
 \\
\midrule
Region $\Region(R)$ & 
\begin{lstlisting}[style=leancell]
def box (R : Rectangle) : Set Vec2 :=
  {p | R.corner.1 ≤ p.1 ∧ p.1 ≤ R.corner.1 + R.width ∧
       R.corner.2 ≤ p.2 ∧ p.2 ≤ R.corner.2 + R.height}
\end{lstlisting}
 \\
\midrule
\Cref{thmF}: reconstruction & 
\begin{lstlisting}[style=leancell]
theorem globalize_localize (B A : Rectangle) : globalize B (localize B A) = A := …
\end{lstlisting}
 \\
\midrule
Frame data of rectangles & 
\begin{lstlisting}[style=leancell]
def rectFrames : FrameData Rectangle Rectangle where
  oplus := geomAdd
  decode := globalize
  localize := localize
  unit := unitFrame
  reconstruct := globalize_localize
\end{lstlisting}
 \\
\midrule
\Cref{thmF}: Minkowski sum & 
\begin{lstlisting}[style=leancell]
theorem add_mem_box_geomAdd (A B : Rectangle) (p q : Vec2)
    (hp : p ∈ box A) (hq : q ∈ box B) : p + q ∈ box (geomAdd A B) := …
theorem exists_decomp_box_geomAdd (A B : Rectangle) (r : Vec2)
    (hr : r ∈ box (geomAdd A B)) :
    ∃ p ∈ box A, ∃ q ∈ box B, p + q = r := …
\end{lstlisting}
 \\
\midrule
\Cref{thmF}: sum of the outputs & 
\begin{lstlisting}[style=leancell]
theorem rect_delta_sum (A B : Rectangle) :
    rectFrames.fadd (rectFrames.delta A B) (rectFrames.delta B A) =
      rectFrames.can (geomAdd A B) := …
\end{lstlisting}
 \\
\end{longtable}
\endgroup

\section{Scope, limitations and a conjecture}\label{sec-final}

\subsection{What the calculus shows}
A function that returns ordinary differences loses the information needed to compute $a+b$ (\cref{thmA}). A function that returns framed differences keeps it: from its two outputs alone, the framed sum returns $a+b$, as the sum of the two origins they carry (\cref{thmB}); its outputs are exactly the coherent pairs (\cref{thmC}); and the framed difference is the only difference that moves the origin while preserving position (\cref{thmD}). The same mechanism applies to any family of objects that serve as frames for one another (\cref{thmE}), and rectangles are a fully worked example (\cref{thmF}).

\subsection{What it does not show}
The calculus does not modify the arithmetic of $G$: with ordinary operations $(a-b)+(b-a)=0$. Its outputs are richer than ordinary differences: a framed output stores its origin, and \cref{thm-outputs} shows that a coherent pair of outputs determines $(a,b)$. The result $a+b$ is therefore not created from less information; it is made available by keeping the information that ordinary subtraction discards.

\subsection{A conjecture: shapes that are their own frames}\label{sec-conjecture}
Rectangles serve as frames for one another: a rectangle is the image of the unit square under a diagonal affine map, these maps form a group that acts simply transitively on rectangles (\PaperRef{prop-affine}{Proposition}), and the Minkowski sum of two rectangles is again a rectangle. \Cref{thmF} follows. We ask which families of shapes have this property.

\begin{definition}[Self-framing family]\label{def-selfframing}
Let $n\geq1$. A family $\mathcal K$ of convex bodies in $\R^n$ (compact convex sets with nonempty interior) is called \emph{self-framing} if there is a closed Lie subgroup $H$ of the affine group of $\R^n$, containing all translations, such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\mathcal K$ is closed under Minkowski addition;
\item $h(K)\in\mathcal K$ for all $h\in H$ and $K\in\mathcal K$;
\item for all $K,K'\in\mathcal K$ there is a unique $h\in H$ with $h(K)=K'$.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop-selfframing}
Let $\mathcal K$ be a self-framing family, $H$ as in \PaperRef{def-selfframing}{Definition}, and $K_0\in\mathcal K$. For $K\in\mathcal K$ let $\varphi_K$ be the unique element of $H$ with $\varphi_K(K_0)=K$, and set $L_B(A):=\varphi_B^{-1}(A)$, $D_B(\ell):=\varphi_B(\ell)$ and $A\gadd B:=A+B$. Then $(\mathcal K,\mathcal K,\gadd,D,L,K_0)$ is a frame datum, and for all $A,B\in\mathcal K$,
\[
\Delta(A,B)\fadd\Delta(B,A)=\can(A+B).
\]
\end{proposition}

\begin{proof}
\par\smallskip\emph{Step 1.} $L_B(A)\in\mathcal K$ by condition (2) applied to $\varphi_B^{-1}\in H$, and $A+B\in\mathcal K$ by condition (1).
\par\smallskip\emph{Step 2 (reconstruction law).} $D_B(L_B(A))=\varphi_B\bigl(\varphi_B^{-1}(A)\bigr)=A$.
\par\smallskip\emph{Step 3.} \Cref{thm-abstract} gives the sum of the two outputs.
\end{proof}

\begin{example}[Generalised boxes]\label{ex-boxes}
Let $\R^n=V_1\oplus\dots\oplus V_k$ be a decomposition into subspaces, $\pi_i$ the associated projections, and $K_i\subset V_i$ a convex body of $V_i$ for each $i$. The family
\[
\mathcal K=\Bigl\{\,t+\sum_{i=1}^k\lambda_iK_i\ :\ t\in\R^n,\ \lambda_1,\dots,\lambda_k>0\,\Bigr\},
\qquad
H=\Bigl\{\,x\mapsto t+\sum_{i=1}^k\lambda_i\pi_i(x)\,\Bigr\},
\]
is self-framing, of dimension $n+k$.
\par\smallskip\emph{Condition (1).} Since each $K_i$ is convex, $\lambda K_i+\lambda'K_i=(\lambda+\lambda')K_i$, hence $\bigl(t+\sum\lambda_iK_i\bigr)+\bigl(t'+\sum\lambda'_iK_i\bigr)=(t+t')+\sum(\lambda_i+\lambda'_i)K_i$.
\par\smallskip\emph{Condition (2).} Since $\pi_i(K_j)=K_i$ if $i=j$ and $\{0\}$ otherwise, the image of $t'+\sum\lambda'_iK_i$ under $x\mapsto t+\sum\lambda_i\pi_i(x)$ is $t+\sum\lambda_i\pi_i(t')+\sum\lambda_i\lambda'_iK_i\in\mathcal K$.
\par\smallskip\emph{Condition (3).} Existence is read off the form of the elements. For uniqueness it suffices that the stabiliser of $K_0=\sum K_i$ is trivial: if $t+\sum\lambda_iK_i=\sum K_i$, projecting onto $V_i$ gives $\pi_i(t)+\lambda_iK_i=K_i$; comparing volumes in $V_i$ gives $\lambda_i=1$, and a compact set equal to its translate by $\pi_i(t)$ forces $\pi_i(t)=0$.
\par\smallskip The rectangles of \cref{sec-rectangles} are the case $n=k=2$, with $V_1$, $V_2$ the axes and $K_1=K_2=[0,1]$; the homothetic copies $t+\lambda K$ of a convex body $K$ are the case $k=1$.
\end{example}

\begin{conjecture}[Classification of self-framing families]\label{conj-main}
Every self-framing family of convex bodies in $\R^n$ is, up to an affine transformation, a family of generalised boxes in the sense of \PaperRef{ex-boxes}{Example}. In particular, the group $H$ has dimension $n+k$ with $1\leq k\leq n$.
\end{conjecture}

The conjecture says that closure under Minkowski addition and being one's own frame, taken together, force a product structure. Neither condition suffices alone: the ``stadiums'' $t+\lambda S+\mu D$, where $S$ is a segment and $D$ a disc in the plane, form a family closed under Minkowski addition, but no affine map sends a stadium to a stadium of different proportions, so no group $H$ is suitable.

\begin{proposition}[The case $n=1$]\label{prop-conj-n1}
\PaperRef{conj-main}{Conjecture} holds for $n=1$: the only self-framing family in $\R$ is the family of all intervals $[c,c+\ell]$, $c\in\R$, $\ell>0$, with $H=\{x\mapsto \alpha x+\beta : \alpha>0\}$.
\end{proposition}

\begin{proof}
\par\smallskip\emph{Step 1.} The convex bodies of $\R$ are the intervals $[c,c+\ell]$, $\ell>0$. Since $H$ contains the translations, $h(x)=\alpha x+\beta$ lies in $H$ if and only if $x\mapsto\alpha x$ does; the set $\Lambda$ of these $\alpha$ is a closed subgroup of $\R^*$, and $|\Lambda|$ is a closed subgroup of $\R_{>0}$.
\par\smallskip\emph{Step 2.} Let $\ell_0$ be the length of $K_0$. By condition (3), the set of lengths of the elements of $\mathcal K$ is $L=|\Lambda|\,\ell_0$, and by condition (1), $L$ is closed under addition.
\par\smallskip\emph{Step 3.} The closed subgroups of $\R_{>0}$ are $\{1\}$, the groups $\alpha^{\Z}$ with $\alpha>1$, and $\R_{>0}$. If $|\Lambda|=\{1\}$, then $2\ell_0\notin L$, contradicting Step~2. If $|\Lambda|=\alpha^{\Z}$, then $2\ell_0$ and $3\ell_0$ lie in $L$, so $2=\alpha^m$ and $3=\alpha^{m'}$ with $m,m'\geq1$, hence $2^{m'}=3^{m}$, which is impossible. Therefore $|\Lambda|=\R_{>0}$, and $\mathcal K$ contains all intervals.
\par\smallskip\emph{Step 4.} If $-1\in\Lambda$, the map $x\mapsto -x$ sends $[-1,1]$ to itself, contradicting uniqueness in condition (3). Hence $\Lambda=\R_{>0}$ and $H=\{x\mapsto\alpha x+\beta:\alpha>0\}$; this is the case $n=k=1$, $K_1=[0,1]$, of \PaperRef{ex-boxes}{Example}.
\end{proof}

\subsection*{A programme of experimental mathematics}
The conjecture lends itself to experimental exploration, in dimension $n=2$ and then $n=3$, in which every step produces exact objects that can be checked.
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item Enumerate the closed Lie subgroups $H$ of the affine group that contain the translations, through their Lie algebras, which are the subalgebras of the affine algebra containing $\R^n$.
\item For each $H$ and for bodies $K_0$ drawn at random among polygons and polyhedra with rational vertices, compute the sums $h_1(K_0)+h_2(K_0)$ exactly through support functions, which satisfy $h_{K+L}=h_K+h_L$, and test whether they lie in the orbit $H\cdot K_0$.
\item For the pairs $(H,K_0)$ that pass this test, compute the stabiliser of $K_0$ in $H$ and check condition (3).
\item Formalise in Lean every family obtained and the computation of the two outputs, on the model of \lean{rect_delta_sum}, together with the proof of \PaperRef{prop-conj-n1}{Proposition}.
\end{enumerate}
A counterexample would refute the conjecture; a catalogue that stays within generalised boxes would be strong evidence for it, and would show which steps a general proof must go through.

\subsection*{What a positive answer would bring}
A positive answer would give the complete list of geometries in which every shape is its own frame. For all these shapes the calculus of this article would apply as it stands: each shape would be described by $n+k$ numbers, each shape could be read in the frame of any other, the sum of the two outputs would return the Minkowski sum, and the coherence of the outputs could be checked without common coordinates. The Minkowski sum is the basic operation of motion planning, where an obstacle is grown by the shape of the robot, of collision detection and of mathematical morphology; throughout the class of generalised boxes these computations would become exact, reduced to a few numbers and verified once and for all in Lean. The conjecture would also say that this class is exactly the boundary: beyond it, no shape can serve as a frame for its kind while remaining closed under addition. The evidence gathered above, namely the case $n=1$, all known examples and the failure of families such as the stadiums, leads us to expect a positive answer.

\subsection*{Acknowledgements}
I used an artificial-intelligence assistant (Claude, Anthropic) during the exploration of the framework and the writing of this article: to explore definitions and examples, to draft and revise the text, and to prepare the Lean formalisation and the figures. I checked all definitions, statements, proofs, computations and references; the formal proofs were verified by the Lean proof assistant, and I take full responsibility for the content of the article.

\appendix
\section{The Lean development}\label{app-lean}

\subsection{Checks of the development}\label{app-lean-checks}
Both files were checked on 12 November 2026 with Lean~4.34.1 and Mathlib~v4.34.1, by the command \texttt{lean <file>.lean} with the library paths supplied through \lean{LEAN_PATH}. There are no errors, no warnings, no \lean{sorry} and no declared axiom. The command \texttt{\#print axioms} reports, for every audited theorem, only a subset of the three standard foundational axioms \lean{propext}, \lean{Quot.sound} and \lean{Classical.choice}; the purely algebraic results, including \cref{thm-impossible,thm-coherent-sum,thm-outputs}, depend at most on \lean{propext} and \lean{Quot.sound}. SHA-256 fingerprints:
\begin{center}
\scriptsize
\begin{tabular}{@{}ll@{}}
\lean{ReperesRectangles.lean} & \lean{0b1634aa85e08ff544413d1af1a238dc2021160bf02c36a97282bc4a457d3c7f}\\
\lean{AffineFramedPositions.lean} & \lean{5567b54970138b6d617dd4731a0ac8b81402ecd3ceb96d9777ad13b08863c867}
\end{tabular}
\end{center}

\subsection{Statements and Lean theorems}\label{app-lean-table}
\Cref{tab-symbols-lean} gives the Lean name of each symbol of the article, and \cref{tab-lean} the Lean theorems that verify each numbered statement. Unless a namespace is indicated, a name refers to \lean{AffineFramedPositions.lean}, in the namespace \lean{FPos} (points), \lean{FrameData} (abstract calculus) or \lean{Rectangle} (rectangles); the names \lean{Repere.identity}, \lean{Rectangles.identity} and \lean{Rectangles.globalize_localize} refer to \lean{ReperesRectangles.lean}.

\begin{table}[H]
\centering
\small
\caption{Symbols of the article and their Lean names.}\label{tab-symbols-lean}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{0.3\textwidth}@{}}
\toprule
Symbol & Lean & Meaning \\
\midrule
$\fp{x}{o}$ & \texttt{$\langle$o, x$\rangle$ : FPos G} & framed object (origin first) \\
$\Pos$, $\emb$, $\rb$ & \lean{pos}, \lean{emb}, \lean{rebase} & position, embedding, change of origin \\
$\fsub$, $\fadd$ & \lean{fsub}, \lean{fadd} & framed difference, framed sum \\
$\Delta$, $\overline{D}$ & \lean{delta}, \lean{reverse} & difference function, reverse \\
coherent pair & \lean{Coherent} & \\
$(X,\Lambda,\gadd,D,L,e)$ & \texttt{FrameData X $\Lambda$} & frame data \\
$\gadd$, $D_B$, $L_B$, $e$ & \lean{oplus}, \lean{decode}, \lean{localize}, \lean{unit} & fields of the frame data \\
$\dec$, $\can$, $\Delta_{\mathbf F}$ & \lean{dec}, \lean{can}, \lean{delta} & abstract operations \\
$\Rect$, $\varphi_R$, $\varphi_R^{-1}$ & \lean{Rectangle}, \lean{toGlobal}, \lean{toLocal} & rectangles and their affine maps \\
$L_B$, $D_B$ on $\Rect$ & \lean{localize}, \lean{globalize} & localisation and decoding \\
$\gadd$ on $\Rect$, $\square$, $\Region$ & \lean{geomAdd}, \lean{unitFrame}, \lean{box} & sum, unit square, region \\
\bottomrule
\end{tabular}
\end{table}

\begingroup
\small
\setlength{\LTpre}{8pt}\setlength{\LTpost}{8pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.3\textwidth}>{\raggedright\arraybackslash}p{0.64\textwidth}@{}}
\caption{Correspondence between the statements of the article and the Lean theorems.}\label{tab-lean}\\
\toprule
Statement & Lean name \\
\midrule
\endfirsthead
\toprule
Statement & Lean name \\
\midrule
\endhead
\bottomrule
\endfoot
\PaperRef{prop-cancel}{Proposition} & \lean{coordinates_cancel}, \lean{ordinary_iff} \\
\Cref{thm-impossible} (\cref{thmA}) & \lean{no_function_of_differences} \\
\PaperRef{lem-Delta-coherent}{Lemma}, \PaperRef{def-reverse}{Definition} & \lean{delta_coherent}, \lean{reverse_coherent}, \lean{reverse_delta} \\
\PaperRef{lem-basic}{Lemma} & \lean{pos_emb}, \lean{emb_injective}, \lean{pos_fsub}, \lean{pos_fadd}, \lean{pos_rebase} \\
\PaperRef{prop-sum}{Proposition} & \lean{fadd_comm}, \lean{fadd_assoc}, \lean{fadd_emb}, \lean{fadd_rebase} \\
\PaperRef{prop-absorption}{Proposition} & \lean{absorption} \\
\PaperRef{prop-torsor}{Proposition} & \lean{rebase_transitive}, \lean{rebase_free} \\
\Cref{thm-coherent-sum} (\cref{thmB}) & \lean{coherent_sum} \\
\PaperRef{cor-signature}{Corollary}, \PaperRef{prop-parity}{Proposition}(2) & \lean{delta_sum}, \lean{identity_emb} \\
\PaperRef{cor-single}{Corollary} & \lean{single_output_sum} \\
\Cref{thm-outputs} (\cref{thmC}) & \lean{coherent_iff}, \lean{delta_injective} \\
\Cref{thm-general} & \lean{FPos.identity}, \lean{Repere.identity} \\
\Cref{thm-unique} (\cref{thmD}) & \lean{fsub_unique} \\
\Cref{thm-charac} & \lean{identity_iff} \\
\Cref{thm-abstract} (\cref{thmE}) & \lean{FrameData.coherent_sum}, \lean{FrameData.delta_sum}, \lean{FrameData.identity}, \lean{FrameData.absorption}, \lean{FrameData.fadd_reframe} \\
\Cref{sec-points-instance} & \lean{pointFrames_fsub_eq}, \lean{pointFrames_fadd_eq} \\
\PaperRef{lem-phi}{Lemma}, \PaperRef{prop-affine}{Proposition} & \lean{toLocal_toGlobal}, \lean{box_eq_image}, \lean{toGlobal_globalize}, \lean{toGlobal_localize} \\
\Cref{thm-rect-reconstruction} & \lean{globalize_localize}, \lean{localize_self} \\
\PaperRef{prop-minkowski}{Proposition} & \lean{add_mem_box_geomAdd}, \lean{exists_decomp_box_geomAdd} \\
\Cref{thm-rect-identity} (\cref{thmF}) & \lean{rect_delta_sum}, \lean{rect_identity}, \lean{Rectangles.identity} \\
\end{longtable}
\endgroup

\subsection{Differences between the text and the Lean development}\label{app-lean-diff}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Framed objects.} The framed object $\fp{x}{o}$ is the structure \texttt{$\langle$o, x$\rangle$ : FPos G}, with the origin first. The difference function is defined as \texttt{delta a b = fsub (emb a) (emb b)}, and the theorem \lean{delta_eq} states that it equals $\fp{a-b}{b}$, as in \PaperRef{def-Delta}{Definition}.
\item \emph{\Cref{thmA}.} The equivalence is \lean{no_function_of_differences}. The consequence for $\Z$, $\R$ and $\R^n$ is not formalised; it follows by taking $g=1$, or a non-zero vector, for which $g+g\neq0$.
\item \emph{\Cref{thmB}.} The statement is split into \lean{coherent_sum}, for an arbitrary coherent pair, and \lean{delta_sum}, for the two outputs of the difference function. That the value is computed from the outputs alone is visible in the statement of \lean{coherent_sum}, whose right-hand side involves only the origins of $D_1$ and $D_2$.
\item \emph{\Cref{thmC}.} The uniqueness of $(a,b)$ is \lean{delta_injective}; its hypothesis is the equality of both outputs. The identification $a=o_2$, $b=o_1$ is made in the proof of \lean{coherent_iff}, which uses the witnesses \texttt{D$_2$.origin} and \texttt{D$_1$.origin}.
\item \emph{\Cref{thmD}.} The theorem \lean{fsub_unique} proves the direct implication. The converse, that $\fsub$ has the two properties, is \lean{origin_fsub} together with \lean{pos_fsub}.
\item \emph{\Cref{thmE}.} The objects and the local data are arbitrary types \lean{X} and \texttt{$\Lambda$}. The theorem \lean{FrameData.coherent_sum} gives $\can(Q_1\gadd P_1)$, the frame of the second output being written first; for the outputs of $\Delta_{\mathbf F}$ this is $\can(A\gadd B)$ (\lean{FrameData.delta_sum}), and no property of $\gadd$ is used.
\item \emph{\Cref{thmF}.} A Lean rectangle carries proofs of $w>0$ and $h>0$. The local data $\ell=(k,\lambda,\mu)$ are themselves represented by a rectangle, so that $\Lambda=\Rect$. The region $\Region(R)$ is the set \texttt{box R}, and the equality $\Region(A\gadd B)=\Region(A)+\Region(B)$ is stated as the two inclusions \lean{add_mem_box_geomAdd} and \lean{exists_decomp_box_geomAdd}.
\item \emph{Rectangles as a group.} The identification of $\Rect$ with the group of diagonal affine maps, stated after \PaperRef{prop-affine}{Proposition}, is not formalised; the formalisation contains the two composition formulas \lean{toGlobal_globalize} and \lean{toGlobal_localize}, and the instance \lean{groupFrames} is defined separately.
\item \emph{The two files.} The file \lean{ReperesRectangles.lean} develops a first version of the calculus with its own structures \lean{Repere} and \lean{Rectangles}. The results cited from it duplicate results of \lean{AffineFramedPositions.lean} and serve as an independent check.
\item \emph{What is not formalised.} The figures, the procedures of \cref{sec-compute} and the numerical examples are not part of the development; the numerical examples were recomputed in exact rational arithmetic.
\end{enumerate}

\needspace{8\baselineskip}
\subsection{Lessons from the formalisation}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Where commutativity is used.} The point results hold over any additive commutative group, and commutativity is genuinely needed in $v+(u-v)=u$. In a non-commutative group the local coordinate must be written $v^{-1}u$; this is the form adopted for group frames (\cref{sec-group-frames}).
\item \emph{Coherence as the key hypothesis.} Formalising \cref{thm-coherent-sum} showed that the only property of the outputs that is used is coherence; this led to stating the main theorem for arbitrary coherent pairs, and to the characterisation \cref{thm-outputs}.
\item \emph{The exact boundary of impossibility.} The formal proof of \cref{thm-impossible} makes visible that the obstruction is the existence of an element with $g+g\neq0$; in groups where $g+g=0$ for all $g$, the ordinary difference already equals the sum.
\item \emph{Positivity as data.} A Lean rectangle carries proofs of $w>0$ and $h>0$; every construction must produce new positivity proofs, which documents where positivity is used.
\item \emph{Hypotheses revealed by the checker.} A first formal proof of \PaperRef{prop-minkowski}{Proposition} failed at step~(iii): the inequality $\sigma-w_B\le\sigma$ needs $w_B>0$. Making this hypothesis explicit fixed the formal and the paper proof alike.
\end{enumerate}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}